\documentclass[11pt,reqno]{amsart}

\usepackage[left=0.88in,right=0.88in,top=0.82in,bottom=0.82in,footskip=22pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\AtBeginEnvironment{thebibliography}{\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Partial sub-quadratic class bounds from generator breadth (Kourovka 15.31)},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 20D15, 20F18, 17B70},
  pdfkeywords={finite p-group, nilpotency class, generator breadth, Kourovka Notebook, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\theoremstyle{plain}

\newcommand{\lean}[1]{\path{#1}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\cl}{\operatorname{cl}}
\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{all_claims}{7}{%
  \ifstrequal{#1}{all_lean}{7}{%
  \ifstrequal{#1}{arith_check_A_max}{60}{%
  \ifstrequal{#1}{best_five_first_exp}{990}{%
  \ifstrequal{#1}{best_main_first_exp}{1727}{%
  \ifstrequal{#1}{best_main_tail_exp}{2743}{%
  \ifstrequal{#1}{best_scan_exp}{4095}{%
  \ifstrequal{#1}{crossover_scan_max}{2000}{%
  \ifstrequal{#1}{decls_verified}{818}{%
  \ifstrequal{#1}{g128_class}{5}{%
  \ifstrequal{#1}{g128_largest_class}{16}{%
  \ifstrequal{#1}{main_claims}{1}{%
  \ifstrequal{#1}{main_lean}{1}{%
  \ifstrequal{#1}{mann_at_1026}{1{,}051{,}651}{%
  \ifstrequal{#1}{pivot_at_1024}{263{,}169}{%
  \ifstrequal{#1}{quad_at_1024}{1{,}048{,}577}{%
  \ifstrequal{#1}{small_upper_3}{6}{%
  \ifstrequal{#1}{sq_first_A}{20}{%
  \ifstrequal{#1}{sq_quad_exp}{380}{%
  \ifstrequal{#1}{sq_vs_th_e38_hi}{1443}{%
  \ifstrequal{#1}{sq_vs_th_e38_lo}{1434}{%
  \ifstrequal{#1}{sq_vs_th_e39_hi}{1520}{%
  \ifstrequal{#1}{sq_vs_th_e39_lo}{1472}{%
  \ifstrequal{#1}{sq_vs_th_first_A}{38}{%
  \ifstrequal{#1}{sq_vs_th_full_A}{40}{%
  \ifstrequal{#1}{subexp5_a6_lhs}{3629}{%
  \ifstrequal{#1}{subexp5_a6_rhs}{3600}{%
  \ifstrequal{#1}{th_at_1024}{1{,}048{,}576}{%
  \ifstrequal{#1}{th_at_1026}{1{,}051{,}649}{%
  \ifstrequal{#1}{th_mann_n}{1026}{%
  \ifstrequal{#1}{th_pivot_n}{16{,}376}{%
  \ifstrequal{#1}{th_quad_n}{1024}{%
  \ifstrequal{#1}{witness_group_count}{6}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{all_claims}{seven}{%
  \ifstrequal{#1}{all_lean}{seven}{%
  \ifstrequal{#1}{arith_check_A_max}{sixty}{%
  \ifstrequal{#1}{best_five_first_exp}{nine hundred ninety}{%
  \ifstrequal{#1}{best_main_first_exp}{one thousand seven hundred twenty-seven}{%
  \ifstrequal{#1}{best_main_tail_exp}{two thousand seven hundred forty-three}{%
  \ifstrequal{#1}{best_scan_exp}{four thousand ninety-five}{%
  \ifstrequal{#1}{crossover_scan_max}{two thousand}{%
  \ifstrequal{#1}{decls_verified}{eight hundred eighteen}{%
  \ifstrequal{#1}{g128_class}{five}{%
  \ifstrequal{#1}{g128_largest_class}{sixteen}{%
  \ifstrequal{#1}{main_claims}{one}{%
  \ifstrequal{#1}{main_lean}{one}{%
  \ifstrequal{#1}{pivot_at_1024}{two hundred sixty-three thousand one hundred sixty-nine}{%
  \ifstrequal{#1}{small_upper_3}{six}{%
  \ifstrequal{#1}{sq_first_A}{twenty}{%
  \ifstrequal{#1}{sq_quad_exp}{three hundred eighty}{%
  \ifstrequal{#1}{sq_vs_th_e38_hi}{one thousand four hundred forty-three}{%
  \ifstrequal{#1}{sq_vs_th_e38_lo}{one thousand four hundred thirty-four}{%
  \ifstrequal{#1}{sq_vs_th_e39_hi}{one thousand five hundred twenty}{%
  \ifstrequal{#1}{sq_vs_th_e39_lo}{one thousand four hundred seventy-two}{%
  \ifstrequal{#1}{sq_vs_th_first_A}{thirty-eight}{%
  \ifstrequal{#1}{sq_vs_th_full_A}{forty}{%
  \ifstrequal{#1}{subexp5_a6_lhs}{three thousand six hundred twenty-nine}{%
  \ifstrequal{#1}{subexp5_a6_rhs}{three thousand six hundred}{%
  \ifstrequal{#1}{th_mann_n}{one thousand twenty-six}{%
  \ifstrequal{#1}{th_pivot_n}{sixteen thousand three hundred seventy-six}{%
  \ifstrequal{#1}{th_quad_n}{one thousand twenty-four}{%
  \ifstrequal{#1}{witness_group_count}{six}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}

\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{best_bound_table}{%
$1$ & $16{,}375$ & $\lfloor (n+2)^2/4\rfloor$ \\
$16{,}376$ & $2^{990}-1$ & $\lfloor (1024n^3)^{1/2}\rfloor$ \\
$2^{990}$ & $2^{999}$ & $n\cdot 2^{5A^2}-1$ \\
$2^{999}+1$ & $2^{1200}-1$ & $\lfloor (1024n^3)^{1/2}\rfloor$ \\
$2^{1200}$ & $2^{1330}$ & $n\cdot 2^{5A^2}-1$ \\
$2^{1330}+1$ & $2^{1430}-1$ & $\lfloor (1024n^3)^{1/2}\rfloor$ \\
$2^{1430}$ & $2^{1727}$ & $n\cdot 2^{5A^2}-1$ \\
$2^{1727}+1$ & $2^{1935}$ & $n\cdot 2^{19A}-1$ \\
$2^{1935}+1$ & $2^{2196}$ & $n\cdot 2^{5A^2}-1$ \\
$2^{2196}+1$ & $2^{2600}$ & $n\cdot 2^{19A}-1$ \\
$2^{2600}+1$ & $2^{2743}$ & $n\cdot 2^{5A^2}-1$ \\
$2^{2743}+1$ & $\text{no upper limit}$ & $n\cdot 2^{19A}-1$ \\
  }{%
  \ifstrequal{#1}{crossover_table}{%
$1{,}023$ & $1{,}047{,}040$ & $1{,}046{,}530$ & $1{,}045{,}507$ \\
$1{,}024$ & $1{,}048{,}576$ & $1{,}048{,}577$ & $1{,}047{,}553$ \\
$1{,}025$ & $1{,}050{,}112$ & $1{,}050{,}626$ & $1{,}049{,}601$ \\
$1{,}026$ & $1{,}051{,}649$ & $1{,}052{,}677$ & $1{,}051{,}651$ \\
  }{%
  \ifstrequal{#1}{witness_table}{%
$C_3$ & $3$ & $3$ & $1$ & $1$ & $1$ \\
$D_8$ & $2$ & $8$ & $1$ & $2$ & $2$ \\
$D_{16}$ & $2$ & $16$ & $2$ & $4$ & $3$ \\
$Q_8$ & $2$ & $8$ & $1$ & $2$ & $2$ \\
$H_{27} = \mathrm{UT}_3(\mathbb{F}_3)$ & $3$ & $27$ & $1$ & $3$ & $2$ \\
$G_{128}$ & $2$ & $128$ & $3$ & $8$ & $5$ \\
  }{%
  \textbf{[MISSING TABLE: #1]}}}}%
}

\title[Partial sub-quadratic class bounds from generator...]{Partial sub-quadratic class bounds from generator breadth (Kourovka 15.31)}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 27, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $1$ of $1$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, and \url{https://mathdiscoveries.org/results/kourovka-15-31-a-uniform-linear-bound-for-class}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Kourovka Problem 15.31 asks whether every finite $p$-group $G$ generated by a subset $S$ of elements each having at most $p^n$ conjugates has nilpotency class $c$ bounded linearly in $n$. That uniform linear bound remains open. As a partial result, for every prime $p$ (including $p=2$), every $n\ge 1$, and unrestricted $|S|$ and product breadths, we prove six sub-quadratic bounds and one quadratic bound. Our main theorem gives $c<n\cdot 2^{19A}$ for $A\ge 8$ with $2n\le 2^{A^2}$, improving on Mann's bound $n^2-n+1$ from $n=2^{380}+1$. Six companion propositions give $4c\le (n+2)^2$ (below Mann's bound from $n=3$), $c^2\le 1024n^3$ (from $n=1026$), two exponent families, $c=O_A(n^{1+2/A})$ and $c=O_A(n^{1+3/A})$, sub-quadratic for $A\ge 3$ and $A\ge 4$, and, when $2n\le 2^{A^3}$, $c<n\cdot 2^{5A^2}$ (hence $c<n\cdot 2^{6A^2}$), for all $A\ge 1$. Lean 4 checks 1 of 1 main theorem (7 of 7 compared, 818 declarations, standard axioms). No human mathematician has yet refereed the proof. Companion page and archive: \url{https://mathdiscoveries.org/results/kourovka-15-31-a-uniform-linear-bound-for-class}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

Let $G$ be a finite $p$-group. The \emph{breadth} of $x \in G$ is the integer $b(x)$ defined by $|G : C_G(x)| = p^{b(x)}$, so $x$ has at most $p^n$ conjugates precisely when $b(x) \le n$. Macdonald conjectured that if $G$ is generated by elements of breadth at most $n$, with no bound on $p$, on the number of generators, or on the breadth of their products, then the nilpotency class $c = \cl(G)$ is bounded in terms of $n$ alone. Vaughan-Lee and Wiegold~\cite{vaughanlee1983} proved this with $c \le n^2 + 1$; Warren and Wiegold~\cite{warren1999} gave another proof, and Mann~\cite{mann1999,mann2001} sharpened the bound to $c \le n^2 - n + 1$ for $n \ge 2$ (at $n = 1$, $n^2 + 1 = 2$ is sharp, by $D_8$, $Q_8$, and $H_{27}$).

In the \emph{Kourovka Notebook}~\cite{khukhro2026}, Ya.\ G.\ Berkovich posed Problem~15.31, which asks for an absolute constant $C$ such that every finite $p$-group generated by elements of breadth at most $n$ has class at most $C n + 1$. That uniform linear bound remains open. As a partial result, we prove seven unconditional class bounds, six sub-quadratic and one quadratic with leading coefficient $1/4$. All hold for every prime $p$ (including $p = 2$), every integer $n \ge 1$, and every generating set $S$, with no restriction on $|S|$ or on product breadths; the quadratic one also holds at $n = 0$.

\begin{highlightbox}
\begin{theorem}[Sub-exponential $\sqrt{\log n}$ class bound]\label{thm:sqrtlog}
Let $p$ be a prime (including $p = 2$), let $n \ge 1$ and $A \ge 8$ be integers with $2n \le 2^{A^2}$, and let $G$ be a finite $p$-group generated by a subset $S \subseteq G$ such that $|G : C_G(x)| \le p^n$ for every $x \in S$. Then the nilpotency class $c = \cl(G)$ satisfies
\[
  c \;<\; n \cdot 2^{19A}.
\]
\end{theorem}
\end{highlightbox}

The least allowed value $A = \max\bigl(8, \lceil\sqrt{\log_2(2n)}\rceil\bigr)$ gives $c \le n \exp\bigl(O(\sqrt{\log n})\bigr)$, a prose deduction outside Lean. Theorem~\ref{thm:sqrtlog} improves on $n^2 + 1$ from $n = 2^{\val{sq_quad_exp}}$ (at $A = \val{sq_first_A}$) and on $n^2 - n + 1$ from $n = 2^{\val{sq_quad_exp}} + 1$; below $n = 2^{\val{sq_quad_exp}}$ it is weaker than $n^2 + 1$.

Among the seven compared bounds, Proposition~\ref{prop:quarter-square} is quadratic yet smallest for $n < \val{th_pivot_n}$. Propositions~\ref{prop:three-halves}--\ref{prop:subexp-two-thirds} give the sub-quadratic steps; Propositions~\ref{prop:near-linear} and~\ref{prop:records} are sub-quadratic for $A \ge 3$ and $A \ge 4$.

\begin{proposition}[Quarter-square bound]\label{prop:quarter-square}
Let $p$ be a prime, let $n \ge 0$ be an integer, and let $G$ be a finite $p$-group generated by a subset $S \subseteq G$ such that $|G : C_G(x)| \le p^n$ for every $x \in S$. Then the nilpotency class $c = \cl(G)$ satisfies
$4c \le (n + 2)^2$.
\end{proposition}

\begin{proposition}[Three-halves bound]\label{prop:three-halves}
Let $n \ge 1$ be an integer, and let $p$, $G$ and $S$ satisfy the group and generator conditions of Theorem~\ref{thm:sqrtlog} at breadth $n$. Then $c = \cl(G)$ satisfies
$c^2 \le 1024\, n^3$.
\end{proposition}

\begin{proposition}[Near-linear exponent family]\label{prop:near-linear}
Let $n, A \ge 1$ be integers, set $h = 2A$ and $K = h^A$, and let $p$, $G$ and $S$ satisfy the group and generator conditions of Theorem~\ref{thm:sqrtlog} at breadth $n$. Then $c = \cl(G)$ satisfies
$c^h \le \bigl(12 K^2 2^K (K + 1)\bigr)^h A\, n^{h + 4}$.
\end{proposition}

\begin{proposition}[Suffix-record exponent family]\label{prop:records}
Let $n, A \ge 1$ be integers, set $K = 4^A$, and let $p$, $G$ and $S$ satisfy the group and generator conditions of Theorem~\ref{thm:sqrtlog} at breadth $n$. Then $c = \cl(G)$ satisfies
$c^A \le \bigl(12 A K^2 (K + 1) 2^K\bigr)^A n^{A + 3}$.
\end{proposition}

\begin{proposition}[Sub-exponential $5A^2$ bound]\label{prop:subexp-five}
Let $n, A \ge 1$ be integers with $2n \le 2^{A^3}$, and let $p$, $G$ and $S$ satisfy the group and generator conditions of Theorem~\ref{thm:sqrtlog} at breadth $n$. Then $c = \cl(G)$ satisfies
$c < n \cdot 2^{5A^2}$.
\end{proposition}

\begin{proposition}[Sub-exponential $6A^2$ bound]\label{prop:subexp-two-thirds}
Let $n, A \ge 1$ be integers with $2n \le 2^{A^3}$, and let $p$, $G$ and $S$ satisfy the group and generator conditions of Theorem~\ref{thm:sqrtlog} at breadth $n$. Then $c = \cl(G)$ satisfies
$c < n \cdot 2^{6A^2}$.
\end{proposition}

\begin{remark}[Partial scope]\label{rem:scope}
None of Theorem~\ref{thm:sqrtlog} or Propositions~\ref{prop:quarter-square}--\ref{prop:subexp-two-thirds} answers Problem~15.31: the uniform linear bound $c \le C n + 1$ remains open. The crossovers against $n^2 + 1$ and $n^2 - n + 1$, the asymptotic forms, and the separate nilpotent Lie algebra corollary (Subsection~\ref{ssec:crossovers}) lie outside the seven Lean-compared theorems.
\end{remark}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/architecture.png}
  \caption{Proof and verification architecture: the reduction to a Lie ring (left), the proofs of the seven bounds (center), and the checks (right).}
  \label{fig:architecture}
\end{figure}

This snippet finds where $\lfloor\sqrt{1024 n^3}\rfloor$ (Proposition~\ref{prop:three-halves}) first falls below $n^2 + 1$ and $n^2 - n + 1$.

\begin{paperbox}[H]
\vspace{2pt}
{\noindent\centering\footnotesize\bfseries Box 1: exact crossovers against $n^2+1$ and $n^2-n+1$\par}
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt
]
from math import isqrt
def first(known, n=1):
    while isqrt(1024 * n**3) >= known(n):
        n += 1
    return n
print(first(lambda n: n*n + 1), first(lambda n: n*n - n + 1))
\end{Verbatim}
\end{paperbox}

\noindent Output: \texttt{\val{th_quad_n} \val{th_mann_n}}.

The proofs have three parts. First, Section~\ref{sec:bridge} reduces $G$ to a content-graded alternating Lie ring $L$ over $\mathbb{Z}/p\mathbb{Z}$ of the same class $c$, with $d < n$ active generators (whenever $c > 2n$) and at most $n$ active output contents per generator. Proposition~\ref{prop:quarter-square} then follows by counting. Second, Section~\ref{sec:sqrtlog} proves Theorem~\ref{thm:sqrtlog}: on some monotone-bin walk of depth $8A$, the generators with a forbidden event carry few marks, so a forest bound forces a chain of $2^{2A}$ other generators, and halving it gives one of them a forbidden event. Finally, Section~\ref{sec:companions} proves Propositions~\ref{prop:three-halves}--\ref{prop:subexp-two-thirds} by content projection, nested sliding brackets, and median-resolution rounding.

Pure-kernel Lean~4 with Mathlib (\texttt{v4.35.0}) verifies \val{main_lean} of \val{main_claims} main theorem and \val{all_lean} of \val{all_claims} compared theorems; Section~\ref{sec:trust-boundary} states what was checked and what was not.

\section{Definitions and the Graded Lie-Ring Reduction}\label{sec:bridge}

\subsection{Group conventions and \texttt{Small\penalty5000{}Generators}}\label{ssec:group-defs}

For any group $G$, write $[x, y] = x^{-1} y^{-1} x y$, $\gamma_1(G) = G$ and $\gamma_{k+1}(G) = [\gamma_k(G), G]$ for $k \ge 1$. Every finite $p$-group is nilpotent, and its nilpotency class $\cl(G)$ is the least $b \ge 0$ with $\gamma_{b+1}(G) = 1$. This is Mathlib's \texttt{Group.\allowbreak{}nilpotency\penalty5000{}Class}, whose \texttt{Subgroup.\allowbreak{}lower\penalty5000{}Central\penalty5000{}Series} is indexed from $0$, so $\operatorname{lcs}_k(G) = \gamma_{k+1}(G)$ (checked in \texttt{Sanity.lean}). A trivial group has class $0$ and a nontrivial abelian group has class $1$.

\begin{definition}[Generator-breadth hypothesis]\label{def:smallgens}
For a finite group $G$, a prime $p$, an integer $n \ge 0$, and a subset $S \subseteq G$, write $\mathrm{SmallGenerators}(p, n, S)$ (in Lean, \texttt{Kourovka1531\allowbreak{}AUniform\allowbreak{}Linear\allowbreak{}Bound\allowbreak{}For\allowbreak{}Class.\allowbreak{}Small\allowbreak{}Generators}) to mean
\[
  \langle S \rangle = G
  \qquad\text{and}\qquad
  |G : C_G(x)| \le p^n \quad \text{for every } x \in S.
\]
\end{definition}

The index $|G : C_G(x)|$ is the size of the conjugacy class of $x$ (also checked in \texttt{Sanity.lean}). The Lean predicate is stated for every group, with an infinite index counted as $0$. If $n = 0$, every $x \in S$ is central, so $G$ is abelian and $\cl(G) \le 1$.

\subsection{Lower central Lie ring modulo $p$}\label{ssec:lcs-mod-p}

Let $G$ be a finite $p$-group of class $c \ge 1$ satisfying $\mathrm{SmallGenerators}(p, n, S)$ with $n \ge 1$, and write $\gamma_k$ for $\gamma_k(G)$. For $k \ge 1$ set $W_k = \gamma_k / (\gamma_{k+1} \gamma_k^p)$, a finite-dimensional vector space over $\mathbb{F}_p$ because $[\gamma_k, \gamma_k] \le \gamma_{2k} \le \gamma_{k+1}$. Moreover $W_c \ne 0$: since $\gamma_{c+1} = 1$, the group $\gamma_c$ is a nontrivial finite abelian $p$-group, so $\gamma_c^p \subsetneq \gamma_c$.

By the three-subgroups lemma, $[\gamma_j, \gamma_k] \le \gamma_{j+k}$, and group commutation descends to well-defined $\mathbb{F}_p$-bilinear brackets $W_j \times W_k \to W_{j+k}$. On $W = \bigoplus_{k=1}^{c} W_k$ the Hall--Witt identity gives the Jacobi identity $[u, [v, w]] = [[u, v], w] - [[u, w], v]$, and because $[g, g] = 1$ in $G$, the bracket is strictly \emph{alternating}: $[v, v] = 0$ for every homogeneous $v$, even when $p = 2$. Since $\langle S \rangle = G$, the images of $S$ in $W_1$ generate $W$ as a graded Lie ring, so $W_c$ is spanned by left-normed brackets $[x_1, x_2, \dots, x_c]$ with $x_j$ in the image of $S$ (writing $[u, v, w] = [[u, v], w]$).

\paragraph{Layer-chain rank bound.}
For $x \in S$ with image $\bar{x} \in W_1$, let $\ad_{\bar{x}}^{(k)} \colon W_k \to W_{k+1}$ denote $v \mapsto [v, \bar{x}]$. We claim that $\sum_{k=1}^{c} \dim_{\mathbb{F}_p}(\operatorname{im} \ad_{\bar{x}}^{(k)}) \le n$. Put $C = C_G(x)$. For each $k \ge 1$, the map $\gamma_k \to W_{k+1}$ given by $g \mapsto [g, x] \bmod \gamma_{k+2}\gamma_{k+1}^p$ is a group homomorphism whose kernel contains both $\gamma_{k+1}$ and $\gamma_k \cap C$. By the second isomorphism theorem, $|\operatorname{im} \ad_{\bar{x}}^{(k)}| \le |\gamma_k : (\gamma_k \cap C)\gamma_{k+1}| = |\gamma_k|\,|\gamma_{k+1} \cap C| / \bigl(|\gamma_{k+1}|\,|\gamma_k \cap C|\bigr)$. The product over $k = 1, \dots, c$ telescopes to $|G : C| \le p^n$, since $\gamma_1 = G$ and $\gamma_{c+1} = 1$, and comparing exponents of $p$ yields the rank bound.

\subsection{Content filtration and pivot multiplicity bound}\label{ssec:content-filtration}

Because $W_c \ne 0$ is spanned by left-normed words in the images of $S$, some finite subset of $S$ generates a graded Lie subring of $W$ reaching degree $c$. Choose an inclusion-minimal such subset $\{g_0, \dots, g_{d-1}\} \subseteq S$, $d \ge 1$, and let $M \subseteq W$ be the graded Lie subring generated by their images in $W_1$. Restricting $\ad_{\bar{g}_j}$ to $M$ cannot increase its rank sum, so the layer-chain rank bound still holds in $M$.

Generator \emph{contents} are vectors $\alpha \in \mathbb{N}^d$ of degree $|\alpha| = \sum_{r=0}^{d-1} \alpha_r$, and $e_r \in \mathbb{N}^d$ is the $r$-th unit vector. Order $\mathbb{N}^d$ by $|\alpha|$ first and then lexicographically; this total order is strictly compatible with addition ($\alpha < \beta \implies \alpha + \gamma < \beta + \gamma$). For $k = |\alpha| \ge 1$, let $F_{\le \alpha} \subseteq M_k$ (respectively $F_{< \alpha} \subseteq M_k$) be the $\mathbb{F}_p$-subspace spanned by all Lie bracket words in $g_0, \dots, g_{d-1}$ of degree $k$ and content $\le \alpha$ (respectively $< \alpha$). Define the content-graded Lie ring $L = \bigoplus_{\alpha \in \mathbb{N}^d \setminus \{0\}} L_\alpha$ with $L_\alpha = F_{\le \alpha} / F_{< \alpha}$.
Because the order respects addition, the bracket on $M$ induces an alternating graded Lie-ring bracket $L_\alpha \times L_\beta \to L_{\alpha+\beta}$ satisfying the Jacobi identity (\texttt{PGroup\penalty5000{}Bridge.lean}, \texttt{pgroup\_\allowbreak{}to\_\allowbreak{}graded\penalty5000{}Lie\penalty5000{}Ring}).

\paragraph{Content-graded rank preservation.}
Two properties of $L$ are needed:
\begin{enumerate}
  \item There is a nonzero left-normed bracket word $w = [x_1, \dots, x_c]$ of degree $c$ in the generators $g_0, \dots, g_{d-1}$, in which every $g_r$ appears at least once.
  \item For each generator $b \in \{g_0, \dots, g_{d-1}\}$, let $H_b$ be the set of active output contents $\alpha = \beta + e_b$ with $[L_\beta, b] \ne 0$, and $T_b = \{|\alpha| : \alpha \in H_b\} = \{m + 1 : [L_m, b] \ne 0\}$ the set of active output degrees, where $L_m = \bigoplus_{|\beta| = m} L_\beta$. Then $|T_b| \le |H_b| \le n$.
\end{enumerate}
For~(1), $M_c \ne 0$ is spanned by bracket words of degree $c$, so there is a least $\alpha$ of degree $c$ with $F_{\le \alpha} \ne F_{< \alpha}$. Then $L_\alpha \ne 0$, and expanding a nonzero word of $L_\alpha$ by Jacobi gives a nonzero left-normed word $w$ of content $\alpha$. Every $g_r$ occurs in $w$, since otherwise a proper subset would reach degree $c$ in $M$.

For~(2), fix $b$ and a degree $k \ge 1$. For each $\alpha \in H_b$ of degree $k + 1$, pick $v_\alpha \in F_{\le \alpha - e_b}$ whose bracket $[v_\alpha, b] \in F_{\le \alpha}$ is nonzero modulo $F_{< \alpha}$. These brackets lie in $\operatorname{im} \ad_{\bar{b}}^{(k)}$ and are linearly independent over $\mathbb{F}_p$: in a nontrivial linear combination, the term of largest content $\alpha$ cannot cancel modulo $F_{< \alpha}$. So at most $\dim_{\mathbb{F}_p}(\operatorname{im} \ad_{\bar{b}}^{(k)})$ elements of $H_b$ have degree $k + 1$. Summing over $k$ and applying the layer-chain rank bound gives $|T_b| \le |H_b| \le n$.

\paragraph{Pivot multiplicity bound and small-class reduction.}
Let $m_r \ge 1$ be the multiplicity of $g_r$ in $w$. We show that for every $0 \le r < d$,
\begin{equation}\label{eq:pivot}
  m_r + d - 2 \;\le\; n,
  \qquad
  c \;=\; \sum_{r=0}^{d-1} m_r \;\le\; d(n - d + 2),
\end{equation}
and in particular, if $c > 2n$, then $3 \le d < n$, $n \ge 4$, and $c \le n^2$. Fix $b = g_r$. By Jacobi and antisymmetry, $w$ is a linear combination of left-normed words of the same content starting at any chosen occurrence of $b$, so some such word $w' = [y_1, \dots, y_c] \ne 0$ has $y_1 = b$. The remaining $m_r - 1$ occurrences of $b$ in $w'$ act on prefixes with strictly increasing $b$-coordinate ($\ge 1$), producing $m_r - 1$ distinct contents in $H_b$ with $b$-coordinate at least $2$.

For each of the $d - 1$ letters $a \ne b$, let $j \ge 2$ be the first position of $a$ in $w'$, and let $U$ be the prefix of length $j - 1$, which starts at $b$ and contains no $a$. Moving $a$ to the front by Jacobi expresses $[U, a]$ as a signed sum of left-normed words starting at $a$ whose other letters are those of $U$. Because $w' \ne 0$, some such word $z$ stays nonzero when followed by $y_{j+1}, \dots, y_c$. In $z$, the first occurrence of $b$ acts on a nonempty prefix containing $a$, no copy of $b$, and no letter whose first appearance in $w'$ is after $j$. Its output content therefore lies in $H_b$, has $b$-coordinate $1$, and identifies $a$ as the letter in its support whose first appearance in $w'$ is latest. These $d - 1$ contents are pairwise distinct and disjoint from the $m_r - 1$ contents above, so $(m_r - 1) + (d - 1) \le |H_b| \le n$, proving~\eqref{eq:pivot}.

Finally, let $c > 2n$. Then $d \ge 2$ by alternation ($[g_0, g_0] = 0$), and $d(n - d + 2) - 2n = (d - 2)(n - d) > 0$ forces $3 \le d \le n - 1$, so $n \ge 4$. Moreover, $4 d(n - d + 2) \le (n + 2)^2 \le 4n^2$ because $4n^2 - (n + 2)^2 = (3n + 2)(n - 2) \ge 0$ for $n \ge 2$. Thus $c \le \lfloor (n + 2)^2 / 4 \rfloor \le n^2$. The inequality~\eqref{eq:pivot} itself needs only $c \ge 1$, and it is all that Proposition~\ref{prop:quarter-square} uses. We make no historical priority claim for this elementary estimate (Section~\ref{sec:prior} says what was searched).

Every bound in Theorem~\ref{thm:sqrtlog} and Propositions~\ref{prop:quarter-square}--\ref{prop:subexp-two-thirds} holds trivially when $c \le 2n$ and $n \ge 1$: $8n \le (n + 2)^2$ because $(n - 2)^2 \ge 0$, $2n < n \cdot 2^{19 \cdot 8}$, $(2n)^2 \le 1024 n^3$, $2n \le 8Kn$ for $K = (2A)^A$ and $K = 4^A$ (Subsection~\ref{ssec:near-linear-records} treats $c < 8Kn$), and $2n < n \cdot 2^{5A^2} \le n \cdot 2^{6A^2}$. So every proof below may pass to the content-graded alternating Lie ring $L$ with $c > 2n$, $3 \le d < n$, and $|T_b| \le |H_b| \le n$.

\section{Proof of Theorem~\ref{thm:sqrtlog}}\label{sec:sqrtlog}

Fix integers $n \ge 1$ and $A \ge 8$ with $2n \le 2^{A^2}$, and let $L$ be the content-graded alternating Lie ring of Subsection~\ref{ssec:content-filtration} with a nonzero left-normed word $w$ of degree $c$. Set $u = 8A$, $D_i = n 2^{i-1}$, $H_0 = A D_u$, $P(i, e) = (H_0 + 2n)\tbinom{u - i + A - e}{A - e} - 2n$ for $1 \le i \le u$ and $1 \le e \le A$, and $c_0 = 2 u P(1, 1)$. We show that $c_0 \le n \cdot 2^{19A}$ and that $c \ge c_0$ is contradictory, in five steps matching \texttt{Sqrt\penalty5000{}Log\penalty5000{}Defs.lean} through \texttt{Sqrt\penalty5000{}Log\penalty5000{}Lie.lean}.

\subsection{Admissible splits and minimal-split sliding}\label{ssec:splits}

Suppose $c \ge c_0$, and replace $w$ by its prefix of length $k_0 = c_0$, which is still nonzero in $L$. We track a \emph{slot state} $F(Y) \ne 0$: here $Y$ is a bracket tree of weight $k = |Y|$ (initially the comb of length $k_0$), and $F \colon L \to L$ is an additive linear context built from frozen outer brackets (initially the identity). Treat the $k$ leaves of $Y$ as distinct marks, even when generators repeat, and let $\gamma \in \mathbb{N}^d$ be the content of $Y$.

A positive integer $w < k$ is an \emph{admissible split} of $(F, Y)$ if there are bracket trees $P, Z$ whose leaf multisets partition the marks of $Y$ with $|P| = w$ and $F([P, Z]) \ne 0$. For $k \ge 2$, the value $k - 1$ is admissible: expanding $Y$ into left-normed combs by Jacobi leaves some nonzero term $[P, b]$.

For an input $p \in [1, k - 1]$, let $w \ge p$ be the \emph{least} admissible split at least $p$, and put $t = w - p$ and $N = t + 1$. Choose a realizing pair $(P, Z)$, expand $P$ into a left-normed comb $[a_1, \dots, a_w]$ retaining $F([P, Z]) \ne 0$, and pass to the child slot $(F', Z)$ with $F'(X) = F([P, X])$ and weight $k' = k - w$.

\paragraph{Minimal-split sliding and $N \le 2n$.}
Keep this notation, and let $Z'$ be any bracket tree of content equal to $Z$ such that $F([P, Z']) \ne 0$. Minimality and Jacobi give four properties:
\begin{enumerate}
  \item For every $d \in [p, w]$, writing $P_d = [a_1, \dots, a_d]$, moving $Z'$ before the last $w - d$ letters of $P$ preserves the evaluation: $F([[P_d, Z'], a_{d+1}, \dots, a_w]) = F([P, Z']) \ne 0$. In particular $[P_d, Z'] \ne 0$.
  \item If $Z' = [U, b]$ for a generator $b$ and tree $U$ (or $Z' = b$ when $|Z'| = 1$), then for every $d \in [p, w]$ either $d + 1 \in T_b$ or $d + |Z'| \in T_b$ (only $d + 1 \in T_b$ when $|Z'| = 1$). Consequently $N = t + 1 \le 2n$.
  \item If $Z' = [U, [b, V]]$ for a generator $b$ and nonempty trees $U, V$ with $q = |U|$ and $z = |V|$ ($q + z = |Z'| - 1$), then for every $d \in [p, w]$ at least one of the four integers
  \begin{equation}\label{eq:four-channels}
    1 + d, \qquad 1 + z + d, \qquad 1 + q + d, \qquad |Z'| + d
  \end{equation}
  lies in $T_b$.
  \item Every admissible split $w'$ of the child slot $(F', Z)$ yields an admissible split $w'$ or $w' + w$ of the parent slot $(F, Y)$.
\end{enumerate}

For~(1), use downward induction on $d$ from $w$ to $p$. The base $d = w$ is $F([P, Z']) \ne 0$. Passing from $d$ to $d - 1$ (for $d > p$) uses the Jacobi identity $[[P_{d-1}, a_d], Z'] = [[P_{d-1}, Z'], a_d] + [P_{d-1}, [a_d, Z']]$.
Inside the outer context $F([\,\cdot\,, a_{d+1}, \dots, a_w])$, sliding the joined factor $[a_d, Z']$ rightward past $a_{d+1}, \dots, a_w$ by Jacobi turns the second term into a signed sum of terms $F([Q, R])$, where $Q$ is formed from $P_{d-1}$ and a subset of $\{a_{d+1}, \dots, a_w\}$, and $R$ absorbs the remaining letters with $[a_d, Z']$. Each such split has $p \le d - 1 \le |Q| \le w - 1$, a range that contains no admissible split by minimality of $w$. Hence the second term evaluates to $0$ under $F$, proving~(1).

For~(2), if $Z' = [U, b]$ then $0 \ne [P_d, [U, b]] = [[P_d, U], b] - [[P_d, b], U]$. If $[[P_d, U], b] \ne 0$ then $d + |U| + 1 = d + |Z'| \in T_b$; otherwise $[P_d, b] \ne 0$, so $d + 1 \in T_b$. When $|Z'| = 1$, $[P_d, b] \ne 0$ directly. Both $d \mapsto d + 1$ and $d \mapsto d + |Z'|$ are injective on $[p, w]$ and $|T_b| \le n$, so $N = w - p + 1 \le 2|T_b| \le 2n$. (Expanding $Z$ into left combs always produces some $Z'$ ending in a letter $b$, so $N \le 2n$ unconditionally.)

For~(3), apply Jacobi twice to $[P_d, [U, [b, V]]] \ne 0$: first split $U$ before or after $[b, V]$ (giving $[[P_d, U], [b, V]] \ne 0$ or $[P_d, [b, V]] \ne 0$), then split $b$ before or after $V$. The four possible surviving brackets of $b$ act on homogeneous arguments of degrees $d$, $d + z$, $d + q$, and $d + q + z = d + |Z'| - 1$, yielding~\eqref{eq:four-channels}.

For~(4), if $F([P, [X_1, X_2]]) \ne 0$ with $|X_1| = w'$, Jacobi gives $F([[P, X_1], X_2]) \ne 0$ (split $w + w'$) or $F([X_1, [P, X_2]]) \ne 0$ (split $w'$).

\subsection{Monotone-bin Pascal walk}\label{ssec:pascal-walk}

The cutoffs $P(i, e)$ satisfy $P(i, A) = H_0$, are nonincreasing in $i$ and $e$, and for $1 \le i < u$ and $1 \le e < A$ obey Pascal's identity
\begin{equation}\label{eq:pascal-room}
  P(i, e) \;=\; P(i + 1, e) + P(i, e + 1) + 2n.
\end{equation}
We build a rooted tree of depth $u = 8A$ with uniform branching $D_i = n 2^{i-1}$ entering level $i \in \{1, \dots, u\}$. Assign each input $p$ at a node to the least bin $e \in \{1, \dots, A\}$ with $N = w - p + 1 \le 2^{eA}$; such a bin exists because $N \le 2n \le 2^{A^2}$ by property~(2).

At level $i$, let $e_i$ be the least bin for which at least $e_i D_i$ inputs $p \in [1, P(i, e_i)]$ fall into bins $\le e_i$. Bin $A$ always qualifies because $P(i, A) = H_0 = A D_u \ge A D_i$. If $e_i \ge 2$, then by minimality fewer than $(e_i - 1) D_i$ inputs in $[1, P(i, e_i - 1)] \supseteq [1, P(i, e_i)]$ lie in bins $\le e_i - 1$. So for every $e_i \ge 1$ at least $D_i$ inputs in $[1, P(i, e_i)]$ have exact bin $e_i$. Fix exactly $D_i$ of them deterministically, and descend to their child slots.

\paragraph{Budget, bin monotonicity, and backward slack ratio.}
Every node along the depth-$u$ walk satisfies three invariants:
\begin{enumerate}
  \item $P(1, 1) \ge 4n$, every step removes $w_i \le P(i, e_i) + 2n \le P(1, 1) + 2n$, and the remaining slot weight satisfies $k_i \ge c_0 / 4 > P(1, 1) \ge 4n$ for all $0 \le i \le u$.
  \item Along every root-to-leaf path, the selected bins are nondecreasing: $e_1 \le e_2 \le \dots \le e_u$.
  \item Writing $t_i = w_i - p_i = N_i - 1$, every path obeys
  \begin{equation}\label{eq:slack-ratio}
    t_r \;\le\; 2^A N_i \qquad \text{whenever } 1 \le r < i \le u.
  \end{equation}
\end{enumerate}
For~(1), $P(1, 1) \ge H_0 = A n 2^{8A-1} \ge 4n$. Since $p_i \le P(i, e_i) \le P(1, 1)$ and $t_i < 2n$, each step removes $w_i \le P(1, 1) + 2n \le \frac{3}{2} P(1, 1)$. After $i \le u$ steps at most $\frac{3}{2} u P(1, 1) = \frac{3}{4} c_0$ is gone, leaving $k_i \ge c_0 / 4 = \frac{1}{2} u P(1, 1) > P(1, 1)$, so all inputs in $[1, P(i, 1)]$ fit inside $[1, k_{i-1} - 1]$.

For~(2), suppose a child node at level $i + 1$ has $f = e_{i+1} < e_i$. If a child input $p' \in [1, P(i + 1, f)]$ has width $N' = w' - p' + 1 \le 2^{fA}$, then by property~(4) of Subsection~\ref{ssec:splits} either $w'$ or $w' + w_i$ is admissible at the parent, so either $p'$ or $p' + w_i$ is a parent input with width $\le 2^{fA}$. Both lie in $[1, P(i, f)]$, because $w_i \le P(i, e_i) + 2n \le P(i, f + 1) + 2n$ and $P(i + 1, f) + P(i, f + 1) + 2n = P(i, f)$ by~\eqref{eq:pascal-room}. Each parent input has at most two preimages, and fewer than $f D_i$ parent inputs in $[1, P(i, f)]$ have bin $\le f$ because $f < e_i$. So fewer than $2 f D_i = f D_{i+1}$ child inputs in $[1, P(i + 1, f)]$ have bin $\le f$, contradicting the choice of $f = e_{i+1}$.

For~(3), if $e_i = 1$, then $e_r = 1$ by~(2), so $t_r < N_r \le 2^A \le 2^A N_i$. If $e_i > 1$, then $N_i > 2^{(e_i - 1)A}$ by exactness of the bin, while $t_r < N_r \le 2^{e_r A} \le 2^{e_i A} = 2^A \cdot 2^{(e_i - 1)A} < 2^A N_i$.

\subsection{Greedy endpoint density and terminal-event count}\label{ssec:terminal}

\paragraph{Greedy endpoint density.}
Let $T \subseteq \mathbb{N}$ be finite and $Q \ge 1$ an integer. Call $x \in \mathbb{N}$ a \emph{left $(Q, T)$-endpoint} if there is $y \ge x$ with $y - x + 1 \le Q \cdot |T \cap [x, y]|$, and a \emph{right $(Q, T)$-endpoint} if there is $x' \le x$ with $x - x' + 1 \le Q \cdot |T \cap [x', x]|$. There are at most $Q|T|$ endpoints of each kind. Indeed, every witnessing interval meets $T$ and has length at most $Q|T|$, so the set of left endpoints is finite. Repeatedly pick the least remaining left endpoint $x$, select a witnessing interval $[x, y]$, and discard all remaining left endpoints in it. The chosen intervals $[x_j, y_j]$ are pairwise disjoint and cover every left endpoint, so there are at most $\sum_j (y_j - x_j + 1) \le \sum_j Q |T \cap [x_j, y_j]| \le Q|T|$ of them. Reflection gives the bound for right endpoints.

For each level $i$ along a walk, let $F_i$ be the slot functional and $\gamma_i \in \mathbb{N}^d$ the content of the stage-$i$ slot (of total degree $k_i = |\gamma_i|$). Say that a bracket tree $P$ \emph{stabilizes} $(F_i, \gamma_i)$ (\texttt{InC} in \texttt{Sqrt\penalty5000{}Log\penalty5000{}Defs.lean}) if $F_i([Z, P]) = 0$ for every tree $Z$ with $\operatorname{cont}(Z) + \operatorname{cont}(P) = \gamma_i$, and let $C_i$ be the set of generators $b \in \{g_0, \dots, g_{d-1}\}$ that stabilize $(F_i, \gamma_i)$. Thus $b \notin C_i$ means that $F_i([Z, b]) \ne 0$ for some tree $Z$ with $\operatorname{cont}(Z) + e_b = \gamma_i$, hence $|Z| = k_i - 1$.

\paragraph{Terminal-event count.}
Give each of the $\prod_{i=1}^u D_i$ root-to-leaf walks equal weight, and fix a generator $b$. We show that the fraction of walks on which $b \notin C_i$ for at least one stage $i \in [6A, 8A]$ (the event \texttt{termEv} in \texttt{Sqrt\penalty5000{}Log\penalty5000{}Events.lean}) is at most $2^{5 - 5A}$ (Lean's \texttt{Sqrt\penalty5000{}Log.\allowbreak{}term\_\allowbreak{}count} proves the coarser $2^{5 - 4A}$, which is all we use).

Fix $i \in [6A, 8A]$ and suppose $b \notin C_i$. Then $F_i([Z, b]) \ne 0$ for some tree $Z$ with $\operatorname{cont}(Z) + e_b = \gamma_i$, so $[Z, b]$ has weight $k_i$ and the same content as the slot at stage $i$. Since $F_i(X) = F_{i-1}([P_i, X])$, property~(2) of Subsection~\ref{ssec:splits} applies to $Z' = [Z, b]$, and every $d \in [p_i, w_i]$ puts either $1 + d$ or $k_i + d$ in $T_b$. One of these two channels collects at least $N_i / 2$ hits in $T_b$:
\begin{itemize}
  \item \emph{Left channel:} $[1 + p_i, 1 + w_i]$ has length $N_i \le 2 |T_b \cap [1 + p_i, 1 + w_i]|$, so $1 + p_i$ is a left $(2, T_b)$-endpoint. Conditional on the prefix before stage $i$, this allows at most $2n$ choices of $p_i$ out of $D_i$.
  \item \emph{Right channel:} $[p_i + k_i, w_i + k_i]$ has length $N_i \le 2 |T_b \cap [p_i + k_i, w_i + k_i]|$ and right endpoint $w_i + k_i = k_{i-1}$. Extend it rightward by $t_{i-1} = w_{i-1} - p_{i-1}$. Because $k_{i-1} + w_{i-1} = k_{i-2}$, the new right endpoint is $k_{i-1} + t_{i-1} = k_{i-2} - p_{i-1}$.
  By~\eqref{eq:slack-ratio}, $t_{i-1} \le 2^A N_i$, so the extended interval has length $N_i + t_{i-1} \le (1 + 2^A) N_i \le 2(1 + 2^A) |T_b \cap [p_i + k_i, k_{i-2} - p_{i-1}]|$, and $k_{i-2} - p_{i-1}$ is a right $(2(1 + 2^A), T_b)$-endpoint. Conditional on the prefix before stage $i - 1$, $k_{i-2}$ is fixed, so at most $2(1 + 2^A)n$ choices of $p_{i-1}$ out of $D_{i-1}$ occur.
\end{itemize}
Summing both fractions over $i = 6A, \dots, 8A$ with $D_i = n 2^{i-1}$, where each geometric sum is at most twice its first term, gives $\sum_{i=6A}^{8A} \bigl(2n/D_i + 2(1 + 2^A)n/D_{i-1}\bigr) \le 2^{3-6A} + (1 + 2^A) 2^{4-6A} \le 2^{5 - 5A} \le 2^{5 - 4A}$.

\subsection{Disjoint-triple local billing for two-sibling paths}\label{ssec:local-billing}

Fix a generator $b \in \{g_0, \dots, g_{d-1}\}$. Say that $b$ admits a \emph{two-sibling path} on a walk if for every $i \in [6A, 8A]$ there exist nonempty trees $U_i, V_i$, of sizes $q_i = |U_i|$ and $z_i = |V_i|$, with $\operatorname{cont}(U_i) + e_b + \operatorname{cont}(V_i) = \gamma_i$ (so $q_i + z_i = k_i - 1$) and $F_i([U_i, [b, V_i]]) \ne 0$,
such that, for every $i \in [6A + 1, 8A]$, either $(q_i, z_i) = (q_{i-1} - w_i, z_{i-1})$ (left move $L$) or $(q_i, z_i) = (q_{i-1}, z_{i-1} - w_i)$ (right move $R$). The trees at different stages need satisfy only this size recursion.

\paragraph{Two-sibling path count via disjoint triples.}
We show that the fraction of walks on which $b$ admits a two-sibling path is at most $2^{-4A}$ (\texttt{Sqrt\allowbreak{}Log.\allowbreak{}Local\allowbreak{}Transport.\allowbreak{}path\_\allowbreak{}bound} in Lean). Condition on any prefix through stage $6A$. There $F_{6A}([U_{6A}, [b, V_{6A}]]) \ne 0$ forces $[b, V_{6A}] \ne 0$, hence $1 + z_{6A} \in T_b$. Since $q_{6A} = k_{6A} - 1 - z_{6A}$, at most $|T_b| \le n$ initial pairs $(q_{6A}, z_{6A})$ are possible.

Partition the $2A$ remaining levels $6A + 1, \dots, 8A$ into $B = \lfloor 2A / 3 \rfloor$ consecutive disjoint triples (leaving zero, one, or two free trailing levels). Fix an initial pair $(q_{6A}, z_{6A})$ and a \emph{prescription} specifying, for each of the $B$ triples, the three shrinking sides $(a, b', c') \in \{L, R\}^3$ ($8$ choices) and one of the four channels in~\eqref{eq:four-channels} ($4$ choices), represented as a subset $S \subseteq \{L, R\}$ with offset $x_i(S)$ equal to $0$, $z_i$, $q_i$, or $q_i + z_i$. There are $(8 \cdot 4)^B = 32^B$ prescriptions. Within a triple $(a, b', c')$ (numbered steps $1, 2, 3$):
\begin{itemize}
  \item If $a = b'$, designate step $2$ as the \emph{witness}; otherwise $c' \in \{a, b'\}$, and we designate step $3$. Thus whenever the witness moves a side $s \in \{L, R\}$, an earlier step in the same triple also moved $s$.
  \item At the witness stage $j$, property~(3) of Subsection~\ref{ssec:splits} guarantees that one of the four channels $1 + x_j(S) + d$ ($d \in [p_j, w_j]$) collects at least $N_j / 4$ hits in $T_b$. Let $S$ be that prescribed channel, and set $K = 4(1 + 2^A)n$.
  \item \emph{Case 1: the witness side does not belong to $S$.} Then $x_j(S) = x_{j-1}(S)$, so the interval $I = [1 + x_{j-1}(S) + p_j,\; 1 + x_{j-1}(S) + w_j]$ has length $N_j \le 4 |T_b \cap I|$, and $1 + x_{j-1}(S) + p_j$ is a left $(4, T_b)$-endpoint. Bill stage $j$: conditional on the prefix before stage $j$, $x_{j-1}(S)$ is determined by $(q_{6A}, z_{6A})$, the prescription, and earlier realized weights $w_\ell$, so at most $4n \le K$ choices of $p_j$ pass.
  \item \emph{Case 2: the witness side belongs to $S$.} By the choice of witness, some earlier step in the same triple moves a side in $S$ (even when $|S| = 1$). Let $r < j$ be the \emph{last} such step. Then $x_j(S) = x_{j-1}(S) - w_j$ and $x_{j-1}(S) = x_r(S) = x_{r-1}(S) - w_r$. The witness interval $[1 + x_j(S) + p_j,\; 1 + x_j(S) + w_j]$ has right endpoint $1 + x_{j-1}(S) = 1 + x_{r-1}(S) - w_r$. Extending it rightward by $t_r = w_r - p_r$ gives an interval $I'$ with right endpoint $1 + x_{r-1}(S) - w_r + t_r = 1 + x_{r-1}(S) - p_r$.
  By~\eqref{eq:slack-ratio}, $t_r \le 2^A N_j$, so $I'$ has length $N_j + t_r \le (1 + 2^A) N_j \le 4(1 + 2^A)|T_b \cap I'|$, and $1 + x_{r-1}(S) - p_r$ is a right $(4(1 + 2^A), T_b)$-endpoint. Bill stage $r$: conditional on the prefix before stage $r$, $x_{r-1}(S)$ is known and $p_r \le w_r \le x_{r-1}(S)$ on any valid path, so $p_r \mapsto 1 + x_{r-1}(S) - p_r$ is injective and at most $K$ choices of $p_r$ pass.
\end{itemize}

The billed stage in each triple and its endpoint test depend only on the prescription, and every test depends only on the prefix before the billed stage and its input $p$. Every level $i \in [6A + 1, 8A]$ has branching $D_i \ge n 2^{6A}$. Put $m = 2^{5A - 3}$. Since $A \ge 8$, $K m = 4(1 + 2^A) n \cdot 2^{5A - 3} = (2^{5A-1} + 2^{6A-1}) n \le n 2^{6A} \le D_i$.
Hence each of the $B$ billed levels admits at most $K \le D_i / m$ passing children per parent, and each unbilled level at most $D_i$. Multiplying backward from level $8A$ to $6A + 1$, each pair (initial pair, prescription) accepts at most $m^{-B} \prod_{i=6A+1}^{8A} D_i$ continuations.

Summing over at most $n$ initial pairs and $32^B$ prescriptions, the fraction of continuations witnessing a two-sibling path is at most $n \cdot 32^B m^{-B}$. Because $A \ge 8$, we have $2B \ge A$ and $2(A + 4) + 5 = 2A + 13 \le 5A - 3$, while $n \le 2^{A^2 - 1} < 2^{A^2}$. Therefore $n \cdot 32^B 2^{4A} \le 2^{A^2 + 4A + 5B} \le 2^{(2A + 13) B} \le 2^{(5A - 3) B} = m^B$, so $n \cdot 32^B m^{-B} \le 2^{-4A}$ uniformly over every prefix through stage $6A$, hence over all walks.

\subsection{Averaging, stabilizer forest, and the halving chain}\label{ssec:halving}

\paragraph{Stabilizer forest bound.}
Let $F$ be a linear context on $L$ with a nonzero left-normed comb $F([a_0, a_1, \dots, a_m]) \ne 0$ ($m = k - 1 \ge 1$) of total content $\gamma = \sum_{j=0}^m e_{a_j}$. Let $\mathcal{S} \subseteq \{g_0, \dots, g_{d-1}\}$ be a set of generators each of which stabilizes $(F, \gamma)$, and let $s$ be the number of indices $j \in \{0, \dots, m\}$ with $a_j \notin \mathcal{S}$. Suppose no chain of $D_0 \ge 1$ letters from $\mathcal{S}$ acts nontrivially on content $\gamma$: there are no $b_1, \dots, b_{D_0} \in \mathcal{S}$ and trees $U, V$ with $\operatorname{cont}(U) + \sum_{j=1}^{D_0} e_{b_j} + \operatorname{cont}(V) = \gamma$ and $F([U, \ad_{b_1} \cdots \ad_{b_{D_0}}(V)]) \ne 0$, where $\ad_b(X) = [b, X]$. (Longer chains are then also excluded, since any excess suffix can be absorbed into $V$.) We prove that $m \le 2 D_0 s$, which is \texttt{Sqrt\penalty5000{}Log.\allowbreak{}forest\_\allowbreak{}bound} in \texttt{Sqrt\penalty5000{}Log\penalty5000{}Forest.lean}.

Applying $[X, y] = -[y, X]$ repeatedly turns $F([a_0, a_1, \dots, a_m]) \ne 0$ into $(-1)^m F([x_1, [x_2, \dots, [x_m, a_0]\dots]]) \ne 0$, where $(x_1, \dots, x_m) = (a_m, \dots, a_1)$ and the base leaf $a_0$ is reserved, whether or not $a_0 \in \mathcal{S}$. Process $x_1, \dots, x_m$ in this order, outermost first, while maintaining an ordered list of root trees $(R_1, \dots, R_r)$ (outermost first) enclosing the remaining tail $W = [x_{t+1}, [\dots, [x_m, a_0]\dots]]$ so that the whole tree $[R_1, [\dots, [R_r, W]\dots]]$ retains content $\gamma$ and nonzero evaluation under $F$. Each root $R$ has weight $w(R)$, unselected leaf count $u(R)$, and a top-down representation $R = [c_1, [\dots, [c_{\ell}, Y]\dots]]$ with $c_1, \dots, c_\ell \in \mathcal{S}$ and chain length $\ell = \ell(R) < D_0$ (possibly $\ell = 0$, $R = Y$), satisfying the invariant $w(R) + 2 D_0 \le 2 D_0 u(R) + 1 + \ell(R)$. Since $1 + \ell(R) \le D_0$, every root satisfies $w(R) \le 2 D_0 u(R) - D_0$.

At step $t$, the next letter $x = x_t$ sits between the root list and the remaining tail $W$:
\begin{itemize}
  \item If $x \notin \mathcal{S}$, append $x$ at the inner end of the root list as a fresh root $R = x$ with $w = 1$, $u = 1$, and $\ell = 0$, satisfying $1 + 2 D_0 = 2 D_0 + 1$.
  \item If $x = b \in \mathcal{S}$, start a pending tree $P = b$ just inside $(R_1, \dots, R_r)$ and move $P$ outward one enclosing root at a time. While $P$ still stabilizes $(F, \gamma)$, let $R$ be the innermost enclosing root still outside $P$, write $W'$ for the inner tree (the passed roots acting on $W$), and let $G$ be the outer context formed by $F$ together with the roots outside $R$. By Jacobi, $G([R, [P, W']]) = G([[R, P], W']) + G([P, [R, W']])$. Follow a nonzero summand. If the first term is nonzero ($P$ \emph{absorbs} $R$), replace $P$ by $[P, R] = -[R, P]$ and remove $R$ from the enclosing list; if the second is nonzero ($P$ \emph{passes} $R$), move $R$ to the inner side of $P$. Each step strictly decreases the number of enclosing roots outside $P$. A stabilizing tree $P$ cannot pass every enclosing root, because at the outermost position $\operatorname{cont}(W') + \operatorname{cont}(P) = \gamma$ forces $F([P, W']) = -F([W', P]) = 0$. So $P$ stops at some stage where it does not stabilize $(F, \gamma)$: there is a tree $U$ with $\operatorname{cont}(U) + \operatorname{cont}(P) = \gamma$ and $F([U, P]) \ne 0$.
\end{itemize}
Because $P = b \in \mathcal{S}$ initially stabilizes $(F, \gamma)$, it absorbs at least one root before stopping. If it absorbs a single root $R_1$ and stops as $P = [b, R_1]$, then $w(P) = 1 + w(R_1)$, $u(P) = u(R_1)$, and $P$ exposes an $\mathcal{S}$-chain of length $\ell(R_1) + 1 \le D_0$ above the base tree of $R_1$. The witness $F([U, P]) \ne 0$ and the forbidden-chain hypothesis rule out $\ell(R_1) + 1 = D_0$, so $\ell(P) = \ell(R_1) + 1 < D_0$ and the invariant is preserved. If $P$ absorbs $q \ge 2$ roots $R_1, \dots, R_q$, then summing $w(R_t) \le 2 D_0 u(R_t) - D_0$ gives $w(P) + 2 D_0 = 1 + \sum_{t=1}^q w(R_t) + 2 D_0 \le 1 + 2 D_0 u(P) + (2 - q) D_0 \le 2 D_0 u(P) + 1$, because $(2 - q) D_0 \le 0$; when $P$ stops, it enters the root list with chain length restarted at $\ell(P) = 0$.

After all $m$ letters are processed, the remaining roots partition the $m$ marks $\{a_1, \dots, a_m\}$ and each satisfies $w(R) \le 2 D_0 u(R)$. The reserved leaf $a_0$ lies outside the roots, so $\sum_R u(R) \le s$ and $m = \sum_R w(R) \le 2 D_0 \sum_R u(R) \le 2 D_0 s$.

Pivoting first sharpens this. Since $F([[a_0, \dots, a_{m-1}], a_m]) \ne 0$, the letter $a_m$ does not stabilize $(F, \gamma)$, so $a_m \notin \mathcal{S}$. By Jacobi and antisymmetry, some left-normed comb of the same content starts at $a_m$ and is nonzero under $F$. Run the argument on that comb. Its reserved leaf is unselected, so $\sum_R u(R) = s - 1$, and at least one root remains because $m \ge 1$. Summing $w(R) \le 2 D_0 u(R) - D_0$ gives $m \le 2 D_0 (s - 1) - D_0$, hence $k \le 1 + (2s - 3) D_0$ and $s \ge 2$. Only $m \le 2 D_0 s$ is formalized and used below.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:sqrtlog}]
First verify $c_0 \le n \cdot 2^{19A}$ for every $A \ge 8$. We have $H_0 + 2n = (A 2^{8A-1} + 2)n \le (A + 1) n 2^{8A-1}$ and $\binom{9A - 2}{A - 1} \le 2^{9A - 2}$. Moreover $16A(A + 1) \le 2^{2A + 2}$ holds for every $A \ge 8$: at $A = 8$, $128 \cdot 9 = 1152 \le 2^{18}$, and incrementing $A$ by $1$ multiplies the left side by less than $2$ and the right side by $4$. Therefore $c_0 = 2u P(1, 1) \le 16A (A + 1) n \cdot 2^{8A - 1} \cdot 2^{9A - 2} \le 2^{2A + 2} \cdot 2^{17A - 3} n < n \cdot 2^{19A}$.

Now suppose toward a contradiction that $c \ge n \cdot 2^{19A} \ge c_0$, and run the walk of Subsection~\ref{ssec:pascal-walk} from the length-$c_0$ prefix. Call a generator $b$ \emph{bad} on a walk if either $b \notin C_i$ for some $i \in [6A, 8A]$ or $b$ admits a two-sibling path on $[6A, 8A]$. By Subsections~\ref{ssec:terminal} and~\ref{ssec:local-billing}, each fixed $b$ is bad on at most a fraction $2^{5 - 4A} + 2^{-4A} \le 2^{6 - 4A}$ of all walks.

Weight each generator $b$ by its multiplicity in the initial length-$c_0$ slot; the weights sum to $c_0$. Averaging over all walks produces a single walk on which the set $\mathcal{B}$ of bad generators accounts for at most $2^{6 - 4A} c_0$ marks in the initial slot, and hence for $s \le 2^{6 - 4A} c_0$ marks in the slot at stage $8A$, since slot contents only shrink along the walk.

Put $\mathcal{S} = \{g_0, \dots, g_{d-1}\} \setminus \mathcal{B}$. Every $b \in \mathcal{S}$ lies in $C_i$ for all $i \in [6A, 8A]$ and admits no two-sibling path on $[6A, 8A]$. Set $D_0 = 2^{2A}$. By invariant~(1) of Subsection~\ref{ssec:pascal-walk}, $k_{8A} \ge c_0 / 4$ and $k_{8A} > 4n \ge 4$, so $k_{8A} - 1 \ge k_{8A} / 2 \ge c_0 / 8$. On the other hand, since $A \ge 8$, $2 D_0 s \le 2 \cdot 2^{2A} \cdot 2^{6 - 4A} c_0 = 2^{7 - 2A} c_0 \le 2^{-9} c_0 < c_0/8 \le k_{8A} - 1$.
By the stabilizer forest bound at stage $8A$, there is a selected chain of length $d_{8A} = D_0 = 2^{2A}$: generators $b_1, \dots, b_{d_{8A}} \in \mathcal{S}$ and nonempty trees $U, V$ on the remaining marks of the slot with $F_{8A}([U, \ad_{b_1} \cdots \ad_{b_{d_{8A}}}(V)]) \ne 0$.

We lift a surviving chain backward from stage $i$ to stage $i - 1$ for $i = 8A, 8A - 1, \dots, 6A + 1$, halving its length at each step. At stage $i$, suppose $F_i([U, \ad_{b_1} \cdots \ad_{b_{d_i}}(V)]) \ne 0$, with total content $\gamma_i$, for a chain of length $d_i \ge 2$ with $b_1, \dots, b_{d_i} \in \mathcal{S}$. For every $b \in C_i$ and any trees $X, Y$ with $\operatorname{cont}(X) + e_b + \operatorname{cont}(Y) = \gamma_i$, Jacobi gives $F_i([X, [b, Y]]) = F_i([[X, b], Y]) - F_i([[X, Y], b]) = F_i([[X, b], Y])$, because $b \in C_i$ kills the second term. Hence any prefix of the $\ad_{b_j}$ operators may be moved onto the left argument $U$ without changing $F_i$. In particular, each $b_j$ in the chain has a valid two-sibling realization at stage $i$ with inner size $|V| + d_i - j$ and outer size $|U| + j - 1$.

Cut the chain at $m = \lfloor d_i / 2 \rfloor$: move $\ad_{b_1}, \dots, \ad_{b_m}$ onto $U$ to form $X = [\dots[U, b_1], \dots, b_m]$, and set $Y = \ad_{b_{m+1}} \cdots \ad_{b_{d_i}}(V)$, so $F_i([X, Y]) \ne 0$. Since $F_i(W) = F_{i-1}([P_i, W])$ with $|P_i| = w_i$ and $\operatorname{cont}(P_i) + \gamma_i = \gamma_{i-1}$, Jacobi at the root gives $0 \ne F_i([X, Y]) = F_{i-1}([[P_i, X], Y]) + F_{i-1}([X, [P_i, Y]])$. At least one term on the right is nonzero:
\begin{itemize}
  \item If $F_{i-1}([[P_i, X], Y]) \ne 0$, retain the $d_i - m \ge \lfloor d_i / 2 \rfloor$ generators $b_{m+1}, \dots, b_{d_i}$ with outer tree $[P_i, X]$ and inner tree $V$. For every retained $b_j$, the inner size $z_{i-1} = z_i$ is unchanged while the outer size increases by $w_i$ (from $i - 1$ to $i$, the left side shrinks by $w_i$).
  \item If $F_{i-1}([X, [P_i, Y]]) \ne 0$, then because $b_1, \dots, b_m \in \mathcal{S} \subseteq C_{i-1}$ also stabilize $F_{i-1}$, move $b_m, \dots, b_1$ back from $X$ onto $[P_i, Y]$, yielding $F_{i-1}([U, \ad_{b_1} \cdots \ad_{b_m}([P_i, Y])]) \ne 0$. Retain the $m$ generators $b_1, \dots, b_m$: for each, the outer size $q_{i-1} = q_i$ is unchanged while the inner size increases by $w_i$ (from $i - 1$ to $i$, the right side shrinks by $w_i$).
\end{itemize}
Starting from $d_{8A} = 2^{2A}$ and halving $2A$ times down to stage $6A$ leaves at least one generator $b^* \in \mathcal{S}$. Its outer and inner sizes from stage $6A$ to stage $8A$ form a two-sibling path, contradicting $b^* \in \mathcal{S}$. Therefore $c < c_0 \le n \cdot 2^{19A}$.
\end{proof}

\section{Proofs of the Six Companion Propositions}\label{sec:companions}

We work in the content-graded alternating Lie ring $L$ of Section~\ref{sec:bridge}.

\subsection{Proof of Proposition~\ref{prop:quarter-square} ($4c \le (n + 2)^2$)}\label{ssec:quarter-square}

If $c = 0$ there is nothing to prove. If $n = 0$, then $G$ is abelian (Subsection~\ref{ssec:group-defs}), so $c \le 1$ and $4c \le 4 = (n + 2)^2$. If $c \ge 1$ and $n \ge 1$, then~\eqref{eq:pivot} gives $4c \le 4d(n + 2 - d) = (n + 2)^2 - (n + 2 - 2d)^2 \le (n + 2)^2$, which proves Proposition~\ref{prop:quarter-square}. \qed

The other five propositions hold trivially when $c \le 2n$ (end of Section~\ref{sec:bridge}), so from here on we assume $c > 2n$, hence $3 \le d < n$, $n \ge 4$, and $c \le n^2$. Fix a nonzero left-normed word $w = [x_1, \dots, x_c] \ne 0$ in $L$.

\subsection{Proof of Proposition~\ref{prop:three-halves} ($c^2 \le 1024 n^3$)}\label{ssec:three-halves}

Let $\mathcal{E} = \{(b, \alpha, \beta) : b \in \{g_0, \dots, g_{d-1}\},\, \alpha, \beta \in H_b\}$ be the set of active content pairs. By Subsection~\ref{ssec:content-filtration}, $|H_b| \le n$, so $|\mathcal{E}| \le d n^2$. Map each $(b, \alpha, \beta) \in \mathcal{E}$ to the plane point $(|\alpha|, |\beta|)$, counting triples with multiplicity.

Consider every integer interval $[i, j]$ with $2 \le i \le j \le c$ and length $\ell = j - i + 1$. Freeze the prefix $[x_1, \dots, x_{i-1}]$ (of content $P$) and the suffix $x_{j+1}, \dots, x_c$ of $w$. Among all ways to partition the $\ell$ marked occurrences of $[i, j]$ into an ordered list of bracket factors acting successively on the frozen prefix with nonzero final evaluation in $w$, maximize the weight $k$ of a single factor $U$. By Jacobi and multilinearity, expand every other factor to single letters (an ordered list $W$ of $t = \ell - k$ singles) and $U$ to a left-normed comb $[b_1, \dots, b_k]$, preserving a nonzero final evaluation.

Set $N = t + 1$. Moving $U$ past a neighboring letter $a$ of $W$ changes the final evaluation by a term containing a factor $[U, a]$ of weight $k + 1$, which vanishes by maximality of $k$. Thus all $N$ placements of $U$ after the first $r$ letters of $W$ ($0 \le r \le t$) give the same nonzero final evaluation. As in property~(2) of Subsection~\ref{ssec:splits}, peeling $b_k$ at each placement puts $i + r$ or $j - t + r$ into $T_{b_k}$, so $N \le 2n$.

If $k \le N$, then $\ell = k + t < 2N \le 4n$; at most $4nc$ intervals satisfy $\ell < 4n$. Assume now that $k > N$. At each placement $r$, peel $N$ successive letters $b_k, b_{k-1}, \dots, b_{k-N+1}$ from $U$ by Jacobi, keeping a nonzero evaluation at every step. At step $h \in \{0, \dots, N - 1\}$, let $B_h = \{b_k, \dots, b_{k-h+1}\}$ be the set of generators already peeled (ignoring repeats), let $q_h$ count the occurrences of letters from $B_h$ in $W$, and write $b = b_{k-h}$ for the next peeled letter. Put $I = [i, i + 2N - 1]$, $J = [j - 2N + 1, j]$, and $K = [\ell - 2N + 1, \ell]$, each containing $2N$ integers.

\paragraph{Content projection outside $B_h$.}
We claim that whenever $q_h < N / 2$, the set $H_b$ contains at least $N / 4$ distinct contents whose degrees all lie in $I$, or at least $N / 4$ whose degrees all lie in $J$. At placement $r$, let $F_r$ be the content of the first $r$ letters of $W$, $V$ the content of $U$, and $L_r, R_r$ the contents of the letters already peeled to the left and right of the remaining comb. If step $h$ peels $b$ to the left, its active output content is $P + F_r + L_r + e_b$ (with degree in $[i, i + t + h] \subseteq I$); if to the right, it is $P + F_r + V - R_r$ (with degree in $[j - t - h, j] \subseteq J$). Project all contents onto the coordinates outside $B_h$; then $L_r$ and $R_r$, supported on $B_h$, vanish. As $r$ runs from $0$ to $t$, each letter of $W$ outside $B_h$ increases the projected degree by $1$, so the projected vectors $\pi(F_r)$ take exactly $N - q_h$ distinct values. Picking one placement per projected value and keeping the more frequent side retains at least $(N - q_h) / 2 \ge N / 4$ placements whose projected outputs differ from $\pi(F_r)$ only by a constant ($\pi(P + e_b)$ on the left, $\pi(P + V)$ on the right), hence are pairwise distinct in $H_b$.

\paragraph{Three types of dense squares.}
Each interval with $k > N$ produces a $2N \times 2N$ square containing at least $\frac{N^2}{8}$ triples of $\mathcal{E}$:
\begin{itemize}
  \item \emph{Type 1 ($q_m \ge N / 2$ for some $m \le N$):} Choose the least such $m$. Every distinct $b \in B_m$ was first peeled at some step $h < m$, where $q_h < N / 2$, so the projection claim gives at least $N / 4$ contents of $H_b$ in one of $I$ or $J$. Meanwhile, placing $U$ last makes all $w_b$ occurrences of $b$ in $W$ act with distinct output degrees in $I$, and placing $U$ first makes them act with distinct output degrees in $J$. Pairing the $\ge N / 4$ contents with the $w_b$ contents on the opposite side (always ordering $I$ first) produces at least $(N / 4) \sum_{b \in B_m} w_b = (N / 4) q_m \ge \frac{N^2}{8}$ distinct triples of $\mathcal{E}$ inside $I \times J$.
  \item \emph{Types 2 and 3 ($q_h < N / 2$ for all $0 \le h < N$):} Apply the projection claim at every step $h$. At least $N / 2$ steps land on the same side, either $I$ (Type~2) or $J$ (Type~3). At each such $h$, the prefix $[b_1, \dots, b_{k-h}]$ of $U$ is nonzero of length $k - h \ge 2$, so its content lies in $H_{b_{k-h}}$ and its degree $k - h = \ell - t - h$ lies in $K$. Pairing the $\ge N / 4$ contents in $I$ (or $J$) with this content in $K$ yields at least $(N / 2)(N / 4) = \frac{N^2}{8}$ distinct triples in $I \times K$ or $J \times K$, since $k - h$ varies injectively with $h$.
\end{itemize}
Within each type, the anchor corner $(i, j)$ (Type~1), $(i, \ell)$ (Type~2), or $(j, \ell)$ (Type~3) determines the interval $[i, j]$.

\paragraph{Greedy packing.}
Within each type, repeatedly choose a remaining square of maximum side $D = 2N$ and discard it together with every remaining square meeting it. Every discarded square has side at most $D$ and the same orientation, so each coordinate of its anchor differs from the chosen anchor by at most $D - 1$, covering at most $(2D - 1)^2 \le 4 D^2$ intervals. Each chosen square holds at least $\frac{N^2}{8} = \frac{D^2}{32}$ triples of $\mathcal{E}$, and chosen squares are disjoint, so each type accounts for at most $4 \cdot 32 |\mathcal{E}| = 128 |\mathcal{E}|$ intervals. Adding the short intervals gives $c(c - 1)/2 \le 4nc + 384 d n^2$, so $c^2 \le 9nc + 768 d n^2$. If $c \ge 36n$, then $9nc \le c^2 / 4$, giving $\frac{3}{4} c^2 \le 768 d n^2$ and hence $c^2 \le 1024 d n^2 \le 1024 n^3$. If $c < 36n$, then $c^2 < 1296 n^2 \le 1024 n^3$ because $n \ge 4$. This proves Proposition~\ref{prop:three-halves}. \qed

\subsection{Proofs of Propositions~\ref{prop:near-linear} and~\ref{prop:records}}\label{ssec:near-linear-records}

Both proofs use one nested sliding-bracket construction and backward window count (\texttt{Near\penalty5000{}Linear\penalty5000{}Lie.lean} and \texttt{Records\penalty5000{}Lie.lean}). Fix an integer $A \ge 1$ and set $R = \lceil (2n)^{1/A} \rceil$, so $2n \le R^A$ and $R \le 2n^{1/A} + 1 \le 3 n^{1/A}$. Let $(h, K) = (2A, h^A)$ for Proposition~\ref{prop:near-linear} and $(h, K) = (A, 4^A)$ for Proposition~\ref{prop:records}.

If $c < 8Kn$, both bounds hold immediately: $8Kn \le 12 K^2 2^K (K + 1) n$ gives $c^h \le (12 K^2 2^K (K + 1))^h A n^{h + 4}$ and $c^A \le (12 A K^2 (K + 1) 2^K)^A n^{A + 3}$. Assume therefore that $c \ge 8Kn$, and put $M = \lfloor c / (2K) \rfloor$, so $c \le 4KM$.

For every tuple $(p_1, \dots, p_K) \in \{1, \dots, M\}^K$, build a nested chain of left-normed combs $U_0 = w, U_1, \dots, U_K$ of weights $k_0 = c > k_1 > \dots > k_K$ as follows. At stage $j \in \{1, \dots, K\}$, freeze the first $p_j$ letters of $U_{j-1}$ and maximize the weight $k_j$ of a single Lie factor $U_j$ among all partitions of the remaining $k_{j-1} - p_j$ letters into factors acting on that prefix with nonzero final evaluation in the outer context. Expand the remaining $t_j = k_{j-1} - p_j - k_j$ letters to single letters and $U_j$ to a left comb; set $N_j = t_j + 1 \le 2n$ and $w_j = p_j + t_j = k_{j-1} - k_j$. Leave $U_j$ in its last placement (so $U_{j-1}$ becomes $[C_j, U_j]$ with $|C_j| = w_j$) and recurse inside $U_j$. Because $j(M + 2n) \le K(c/(2K) + 2n) \le 3c/4$, we have $k_j \ge c/4 \ge 2$ at every stage, so all choices fit.

Stopping at any stage $m \le K$, the updated bracket tree $U_j$ at every earlier stage $j \le m$ still has weight $k_j$ and still sits inside the same outer context and $p_j$-letter prefix; hence sliding it through all $N_j$ placements at stage $j$ (holding other stages fixed) preserves the nonzero evaluation. Let $b$ be the final letter of the left comb $U_m = [V, b]$ ($|V| = k_m - 1$). Then $k_m \in T_b$, and for every $j \le m$ and every $0 \le r < N_j$, expanding $[X, [C_{j+1}, \dots, [C_m, [V, b]]\dots]]$ via Jacobi puts a subset of $(w_{j+1}, \dots, w_m, k_m - 1)$ before $b$:
\begin{equation}\label{eq:nested-degree}
  p_j + 1 + r + \delta \;\in\; T_b
\end{equation}
for some subset sum $\delta$ of $(w_{j+1}, \dots, w_m, k_m - 1)$ (at most $2^K$ subsets, allowed to vary with $r$).

Assign each $N_j \in [1, 2n]$ the least bin $a_j \in \{1, \dots, A\}$ with $N_j \le R^{a_j}$, so $R^{a_j - 1} \le N_j \le R^{a_j}$.

\paragraph{Bin selection.}
For any sequence $(a_1, \dots, a_K) \in \{1, \dots, A\}^K$:
\begin{enumerate}
  \item If $K = h^A$, there exist $h$ positions $1 \le j_1 < \dots < j_h \le K$ sharing a single bin $a$ such that $a_\ell \le a$ for every $j_1 \le \ell \le j_h$.
  \item If $K = 4^A$ and $h = A$, there exist $h$ positions $1 \le j_1 < \dots < j_h \le K$ such that for every $s \in \{1, \dots, h\}$ and every $\ell \in [j_s, j_h]$, we have $a_\ell \le a_{j_s}$.
\end{enumerate}
For~(1), induct on $A$. If $A = 1$ all entries equal $1$. For $A > 1$, if the value $A$ occurs at least $h$ times, choose $h$ of its positions. Otherwise deleting its at most $h - 1$ occurrences leaves at most $h$ gaps, one of length at least $h^{A-1}$ (since $h(h^{A-1} - 1) + h - 1 < h^A$), where induction applies.

For~(2), we prove more generally that every sequence of length $2^{A + r}$ over $\{1, \dots, A\}$ ($r \ge 0$) has $r$ suffix-dominating positions $j_1 < \dots < j_r$. If $r = 0$ this is vacuous; if $A = 0$ no sequence exists. For $A, r \ge 1$, split the sequence into two halves of length $2^{A + r - 1}$. If the first half has no entry equal to $A$, recurse in it with $(A - 1, r)$; otherwise pick such an entry's position as $j_1$ (it dominates the entire remainder) and recurse in the second half with $(A, r - 1)$. Setting $r = A$ gives $2^{2A} = 4^A$.

\paragraph{Backward window count.}
Stop each tuple at $m = j_h$ from the bin selection. Fix the positions $j_1 < \dots < j_h$ ($\le K^h$ choices), the bin data ($A$ choices for a common bin in~(1), $A^h$ for individual bins in~(2)), the pair $(b, k_m)$ ($\le d n \le n^2$ choices), and the $K - h$ unselected coordinates $p_\ell$ ($M^{K-h}$ choices). Decode $p_{j_h}, p_{j_{h-1}}, \dots, p_{j_1}$ in this order.

At position $j = j_s$ with bin $a = a_j$, all later $p_\ell$ ($j < \ell \le m$) and $k_m$ are already fixed. Replacing each $w_\ell$ by $p_\ell$ in~\eqref{eq:nested-degree} leaves at most $2^K$ known base offsets $D$, while the omitted sum $r + \sum_{\ell \in S} t_\ell$ is nonnegative and strictly less than $(K + 1) R^a$ because $t_\ell < N_\ell \le R^a$ for every $j \le \ell \le m$. For each feasible $p_j$, choose one witnessing chain; as $r$ varies over $0 \le r < N_j$, the pairs $(\text{subset}, z) \in 2^{\{j+1,\dots,m\}\cup\{\star\}} \times T_b$ are pairwise distinct (within one chain, the subset fixes the exact offset $\delta$, so $z$ determines $r$), supplying at least $N_j \ge R^{a-1}$ incidences. Conversely, each of the at most $2^K n$ pairs satisfies $p_j + 1 + D \le z \le p_j + D + (K + 1) R^a$, hence accommodates at most $(K + 1) R^a$ values of $p_j$. Double counting bounds the number of feasible $p_j$ by $2^K n (K + 1) R^a / R^{a-1} = 2^K (K + 1) n R$, independently of $a$.

In case~(1) ($h = 2A$, $K = h^A$, common bin), covering all $M^K$ tuples gives $M^K \le K^h A n^2 M^{K - h} \allowbreak\bigl(2^K (K + 1) n R\bigr)^h$. Cancelling $M^{K - h}$, multiplying by $(4K)^h$ (using $c \le 4KM$), and substituting $R^h = R^{2A} \le (3 n^{1/A})^{2A} = 3^h n^2$ yields $c^h \le \bigl(4K \cdot K \cdot 2^K (K + 1) \cdot 3\bigr)^h A n^{h + 4} = \bigl(12 K^2 2^K (K + 1)\bigr)^h A n^{h + 4}$, proving Proposition~\ref{prop:near-linear}.

In case~(2) ($h = A$, $K = 4^A$, individual bins), the bin factor is $A^A$, giving $M^K \le (K A)^A n^2 M^{K - A} \allowbreak\bigl(2^K (K + 1) n R\bigr)^A$. Cancelling $M^{K - A}$, multiplying by $(4K)^A$, and using $R^A \le 3^A n$ yields $c^A \le \bigl(12 A K^2 (K + 1) 2^K\bigr)^A n^{A + 3}$, proving Proposition~\ref{prop:records}. \qed

\subsection{Proofs of Propositions~\ref{prop:subexp-five} and~\ref{prop:subexp-two-thirds}}\label{ssec:subexp-five}

Since $5A^2 \le 6A^2$, Proposition~\ref{prop:subexp-two-thirds} follows from Proposition~\ref{prop:subexp-five}, so it suffices to prove $c < n \cdot 2^{5A^2}$ for every $n \ge 1$ and $A \ge 1$ with $2n \le 2^{A^3}$.

Assume toward a contradiction that $c \ge n \cdot 2^{5A^2}$. Since $c > 2n$, \eqref{eq:pivot} gives $c \le n^2$. Combining this with $2n \le 2^{A^3}$ yields $2^{5A^2 + 1} \le 2n \le 2^{A^3}$, so $5A^2 + 1 \le A^3$, which forces $A \ge 6$ (at $A = 5$, $126 > 125$).

\paragraph{Linear-step monotone walk.}
Set $h = A$, $\Delta = A^2$, $u = 4A^2 - 3A$, $s_0 = 3A^2 - A - 3$, $L = 2A - 2$, and $M = A^2 - 4A + 7$ (as in \texttt{Subexp\penalty5000{}Five\penalty5000{}Lie.lean}), so there are $M = u - s_0 - L + 2$ consecutive windows $I_r = \{j, \dots, j + L - 1\}$ with $j = s_0 + r$ ($0 \le r < M$) inside $[s_0, u]$. Define the cutoffs $P(i, d) = (u + 1 - i)(u + 1)^{h - d} h 2^{u - 1} n$ for $1 \le i \le u$ and $1 \le d \le h$.
For $1 \le i < u$ and $1 \le e < d \le h$, put $K_0 = (u + 1)^{h - e - 1} h 2^{u - 1} n$. Since $h - d \le h - e - 1$, $i \ge 1$, and $h = A \ge 6$ gives $K_0 \ge 6n \ge 2n$, we have $P(i, e) - P(i + 1, e) = (u + 1) K_0$ and $P(i, d) \le (u + 1 - i) K_0$, and hence $P(i, e) - P(i + 1, e) - P(i, d) \ge i K_0 \ge K_0 \ge 2n$, which gives transfer room $P(i + 1, e) + P(i, d) + 2n \le P(i, e)$ analogous to~\eqref{eq:pascal-room}. Run the monotone-bin walk of Subsection~\ref{ssec:pascal-walk} with bin width $\Delta = A^2$ (assigning $N \in [1, 2n]$ the least $d \in \{1, \dots, A\}$ with $N \le 2^{d A^2}$, feasible because $2n \le 2^{A^3}$), branching $D_i = n 2^{i-1}$, and initial slot weight $c \ge n \cdot 2^{5A^2}$.

For the slot budget, every $A \ge 6$ satisfies $u + 1 = 4A^2 - 3A + 1 \le 2^{A + 1}$ (at $A = 6$, $127 \le 128$), $A \le 2^{\lfloor A/2 \rfloor}$ ($6 \le 8$), $M \le 2^{A - 1}$ ($19 \le 32$), and $L + 1 = 2A - 1 \le 2^{\lfloor A/2 \rfloor + 1}$ ($11 \le 16$). Summing $P(i, 1) + 2n$ over $1 \le i \le u$ plus $P(1, 1) + 2$ fits inside $n \cdot 2^{\lfloor A/2 \rfloor + (A + 1)^2 + (u - 1)} = n \cdot 2^{5A^2 - A + \lfloor A/2 \rfloor} \le n \cdot 2^{5A^2} \le c$, so every step fits with $k_i \ge 2$. By the doubling argument of invariant~(2) in Subsection~\ref{ssec:pascal-walk}, every path has nondecreasing bin scales $x_i = d_i A^2$ ($A^2 \le x_i \le A^3$, $2^{x_i - A^2} \le N_i \le 2^{x_i}$).

\paragraph{Median-resolution backward decoding.}
Fix a window $I = \{j, \dots, m\}$ of length $L = 2A - 2$ ($m = j + L - 1$), a node just before level $j$, and a nondecreasing bin profile $(d_j, \dots, d_m)$ on $I$. Set the \emph{upper-median index} $m_1 = j + A - 1 = j + L / 2$, resolution scale $Y = x_{m_1}$, and modulus $W = 2^Y \le 2^{A^3}$. Put $H = P(1, 1) + 2n + 2^{A^3}$; using $u \le u + 1$ in $P(1, 1)$ gives $H \le 2^{\mathrm{expH}(A)}$, where $\mathrm{expH}(A) = A^3 + \lfloor A/2 \rfloor + A(A + 1) + u - 1$.
For each continuation $(p_j, \dots, p_m)$ with this profile, record:
\begin{enumerate}
  \item the final letter $b$ of the comb at stage $m$ ($\le d \le n$ choices);
  \item the quotient $q = \lfloor (k_{j-1} - k_m) / W \rfloor$ with remainder $0 \le \rho < W$ (since $k_{j-1} - k_m \le L(P(1, 1) + 2n)$, at most $1 + L(P(1, 1) + 2n)/W \le L H / W$ choices);
  \item for each $\ell \in \{j + 1, \dots, m\}$, the slack quotient $q_\ell = \lfloor t_\ell / W \rfloor$ with remainder $0 \le r_\ell < W$ (at most $2^{(x_\ell - Y)_+}$ choices, because $q_\ell = 0$ if $x_\ell \le Y$ and $0 \le q_\ell < 2^{x_\ell - Y}$ if $x_\ell > Y$).
\end{enumerate}

Decode backwards from $m$ down to $j + 1$ inside each fiber $(b, q, q_{j+1}, \dots, q_m)$. By sliding property~(1) of Subsection~\ref{ssec:splits}, all $N_i$ placements at level $i$ keep the tree nested through stage $m$ nonzero, and each expands as in~\eqref{eq:nested-degree} to a degree in $T_b$. So at level $i \in \{j + 1, \dots, m\}$ with $(p_{i+1}, \dots, p_m)$ fixed, each feasible $p_i$ yields at least $N_i \ge 2^{x_i - A^2}$ distinct triples $(S, \varepsilon, z)$ ($S \subseteq \{i + 1, \dots, m\}$, $\varepsilon \in \{0, 1\}$, $z \in T_b$) satisfying $z = 1 + p_i + r + \sum_{\ell \in S} (p_\ell + q_\ell W + r_\ell) + \varepsilon (k_{j-1} - 1 - qW - \rho)$.
Across all continuations in the fiber, the unknown additive error $\mathrm{err}_i = r + \sum_{\ell \in S} r_\ell - \varepsilon \rho$ lies in $[-(W - 1),\; 2^{x_i} - 1 + (L - 2)(W - 1)]$, an integer interval of size at most $L \cdot 2^{\max(x_i, Y)} = L \cdot 2^{x_i + (Y - x_i)_+}$. There are at most $2^{m - i + 1} n$ triples $(S, \varepsilon, z)$, so double counting bounds the number of feasible $p_i$ by $2^{m - i + 1} n \cdot L \cdot 2^{x_i + (Y - x_i)_+} / 2^{x_i - A^2} = n L \cdot 2^{(m - i + 1) + A^2 + (Y - x_i)_+}$.

At the first level $j$, since $x_j \le Y$ implies $t_j < W$, the identity $p_j = qW - \sum_{\ell = j + 1}^m (p_\ell + q_\ell W) + \rho - t_j - \sum_{\ell = j + 1}^m r_\ell$ leaves at most $(L + 1) W$ options for $p_j$, cancelling $1 / W$ from the quotient count. Multiplying across $i = j + 1, \dots, m$, combining $(x_i - Y)_+ + (Y - x_i)_+ = |x_i - Y|$, and noting that $\sum_{i = j + 1}^m (m - i + 1) = L(L - 1) / 2$ cancels the triangle $\sum_{i = j}^m (i - j) = L(L - 1) / 2$ in $\prod_{i \in I} D_i = n^L 2^{L(j - 1) + L(L - 1) / 2}$, the fraction of continuations with this profile is at most $(L + 1) L^L H \cdot 2^{(L - 1) A^2 + \sum_{i = j + 1}^m |x_i - Y| - L(j - 1)}$.

Sum over all $M \le 2^{A - 1}$ windows $I_r$ ($j \ge s_0$) and at most $h^L \le 2^{L \lfloor A/2 \rfloor}$ profiles per window. With $(L + 1) L^L < (L + 1)^{L + 1} \le 2^{(L + 1)(\lfloor A/2 \rfloor + 1)}$, put $E_5(A) = (A - 1) + L\lfloor A/2 \rfloor + (L + 1)(\lfloor A/2 \rfloor + 1) + (L - 1) A^2$ and $F_5(A) = L(s_0 - 1) - \mathrm{expH}(A) - E_5(A)$. Then the union bound yields a single root-to-leaf path on which every window $I_r$ ($0 \le r < M$) satisfies
\begin{equation}\label{eq:five-window}
  F_5(A) \;\le\; \sum_{i = s_0 + r + 1}^{s_0 + r + L - 1} \bigl|x_i - x_{s_0 + r + A - 1}\bigr|.
\end{equation}

\paragraph{Overlap bound and polynomial closure.}
Write $\delta_t = x_{t + 1} - x_t \ge 0$. Inside a window $I_r$, the sequence without its first entry has odd length $L - 1 = 2A - 3$ with midpoint $s_0 + r + A - 1$, splitting into $A - 2$ edges on each side. Expanding $|x_i - x_{s_0 + r + A - 1}|$ as a sum of $\delta_t$ weights the $p$-th edge from the outer end by $p$ ($1 \le p \le A - 2$). Summing~\eqref{eq:five-window} over all $0 \le r < M$, each edge $\delta_t$ appears at most once at every relative position on each side, so its total coefficient is at most $2 \sum_{p=1}^{A-2} p = (A - 2)(A - 1)$.
Since $x_u - x_{s_0} \le A^3 - A^2 = (A - 1) A^2$, summing~\eqref{eq:five-window} yields $M \cdot F_5(A) \le (A - 2)(A - 1)^2 A^2$. However, substituting $\lfloor A/2 \rfloor \le A / 2$ yields $F_5(A) \ge 3A^3 - 12A^2 - 6A + 10$. Writing $A = t + 6$ ($t \ge 0$), direct expansion gives $M \cdot F_5(A) - (A - 2)(A - 1)^2 A^2 \ge 2t^5 + 40t^4 + 298t^3 + 996t^2 + 1286t + 10 \ge 10 > 0$ for every $A \ge 6$ (at $A = 6$, $\val{subexp5_a6_lhs} > \val{subexp5_a6_rhs}$), a contradiction. This proves Propositions~\ref{prop:subexp-five} and~\ref{prop:subexp-two-thirds}. \qed

\section{Crossovers, Lean Calibration, and Computation}\label{sec:computation}

\subsection{Crossover comparison and remarks outside Lean}\label{ssec:crossovers}

We compare the seven formalized bounds with $n^2 + 1$~\cite{vaughanlee1983,warren1999} and $n^2 - n + 1$ ($n \ge 2$)~\cite{mann1999,mann2001} by integer deductions outside Lean.
\begin{itemize}
  \item Proposition~\ref{prop:quarter-square} beats $n^2 + 1$ from $n = 2$ and $n^2 - n + 1$ from $n = 3$, since $(n^2 - n + 1) - (n + 2)^2/4 = n(3n - 8)/4$.
  \item Proposition~\ref{prop:three-halves} ($c \le \lfloor \sqrt{1024 n^3} \rfloor$) first beats $n^2 + 1$ at $n = \val{th_quad_n}$ ($\val{th_at_1024} < \val{quad_at_1024}$) and $n^2 - n + 1$ at $n = \val{th_mann_n}$ ($\val{th_at_1026} < \val{mann_at_1026}$). It overtakes Proposition~\ref{prop:quarter-square} only from $n = \val{th_pivot_n}$ onward.
  \item For Theorem~\ref{thm:sqrtlog} ($c \le n \cdot 2^{19A} - 1$ with $A \ge 8$ and $n \le 2^{A^2 - 1}$), improving on $n^2 + 1$ requires $n \ge 2^{19A}$, so $19A \le A^2 - 1$, first satisfied at $A = \val{sq_first_A}$ and $n = 2^{\val{sq_quad_exp}}$. There the bound is $n^2 - 1 > n^2 - n + 1$, but at $n = 2^{\val{sq_quad_exp}} + 1$ it is $n(n - 1) - 1 < n^2 - n + 1$. For $A \ge 21$, $(A - 1)^2 - 1 \ge 19A$, so Theorem~\ref{thm:sqrtlog} beats both quadratic bounds for all $n \ge 2^{\val{sq_quad_exp}} + 1$.
  \item Theorem~\ref{thm:sqrtlog} is below Proposition~\ref{prop:three-halves}, $n \cdot 2^{19A} - 1 < \lfloor \sqrt{1024 n^3} \rfloor$, precisely when $n \ge 2^{38A - 10}$. Within $n \le 2^{A^2 - 1}$ this occurs first at $A = \val{sq_vs_th_first_A}$ on $[2^{\val{sq_vs_th_e38_lo}}, 2^{\val{sq_vs_th_e38_hi}}]$, again at $A = 39$ on $[2^{\val{sq_vs_th_e39_lo}}, 2^{\val{sq_vs_th_e39_hi}}]$, and across every full dyadic bin from $A = \val{sq_vs_th_full_A}$ onward.
\end{itemize}

\paragraph{Smallest of the seven compared bounds.}
Table~\ref{tab:best-bound} lists which of the seven compared bounds is smallest at each $n \ge 1$ ($A$ least allowed). It rests on a finite scan and an analytic tail, both outside Lean. For $n \le 2^{\val{best_scan_exp}}$, \texttt{compute.py} compares the integer bounds exactly on each range of $\lceil \log_2(2n) \rceil$. Beyond that, $M = \lceil \log_2(2n) \rceil > 4^6$, and Theorem~\ref{thm:sqrtlog} bounds $c/n$ by $2$ to a power below $19(\sqrt{M} + 1)$. The exponent is at least $5M^{2/3}$ for Proposition~\ref{prop:subexp-five} and above $M/2$ for Propositions~\ref{prop:quarter-square} and~\ref{prop:three-halves}, and both exceed $19(\sqrt{M} + 1)$ for $M \ge 4^6$.

Three families never appear. Proposition~\ref{prop:subexp-two-thirds} is weaker than Proposition~\ref{prop:subexp-five}. Propositions~\ref{prop:near-linear} and~\ref{prop:records} have the form $c \le C n^{1 + e/A}$ with $C > 2^K$, where $e = 2$, $K = (2A)^A$ or $e = 3$, $K = 4^A$. If $2e \ge A$, this exceeds $32 n^{3/2}$. If $2e < A$ and $n \ge 2$, put $\ell = \log_2 n$. The bound on $c/n$ is then $2$ to a power above $K + e\ell/A \ge 2\sqrt{eK\ell/A} > 52\sqrt{\ell}$, and $K > 152$, while the exponent in Theorem~\ref{thm:sqrtlog} is at most $\max\bigl(152, 19(\sqrt{\ell + 2} + 1)\bigr)$ with $19(\sqrt{\ell + 2} + 1) \le 19(\sqrt{3} + 1)\sqrt{\ell} < 52\sqrt{\ell}$. At $n = 1$ Proposition~\ref{prop:quarter-square} gives $2$, which is smaller.

\begin{table}[!htbp]\papertablefit{1}
\centering
\caption{Smallest of the seven compared bounds on $c$ for $n \ge 1$ ($A$ least allowed).}
\label{tab:best-bound}
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{lll}
\toprule
First $n$ & Last $n$ & Smallest bound \\
\midrule
\valtable{best_bound_table}
\bottomrule
\end{tabular}
\end{table}

\paragraph{Small breadth (outside Lean).}
Let $c(n)$ be the maximum class of a finite $p$-group (over all primes $p$) generated by elements of breadth at most $n$. The dihedral group of order $2^{n+2}$, generated by two reflections of breadth $n$, gives $c(n) \ge n + 1$. Proposition~\ref{prop:quarter-square} and Mann's bound give $c(1) = 2$ and $c(2) = 3$. At $n = 3$ their minimum is $\val{small_upper_3}$, while $G_{128}$ (Table~\ref{tab:witnesses}), generated by two elements of breadth $3$, has class $\val{g128_class}$ and largest conjugacy class $\val{g128_largest_class}$ (not a class-breadth counterexample; Section~\ref{sec:prior}), so $C \ge 4/3$ in Problem~15.31.

Class $6$ does not occur at $n = 3$, so $c(3) = 5$. Suppose $c = 6$ and $n = 3$, with $L$ and $w$ as in Subsection~\ref{ssec:content-filtration}. By~\eqref{eq:pivot}, $d \in \{2, 3\}$ and every $m_r = 5 - d$, so the contents found in the proof of~\eqref{eq:pivot} are all of $H_b$, for every letter $b$: $d - 1$ with $b$-coordinate $1$, and one with each $b$-coordinate $2, \dots, 5 - d$. As there, each letter starts some nonzero left-normed word with the content of $w$.
If $d = 2$, let $x = [a, b]$ for the two letters $a, b$. Up to sign and exchange of $a$ and $b$, $w = [x, a, \dots]$. Its second $b$ acts on a prefix containing $a$ at least twice, so $e_a + 2e_b \notin H_b$ and $[x, b] = 0$. Then $[x, a, b] = [x, b, a] + [x, [a, b]] = 0$, so $w = [x, a, a, b, b]$; but $[x, a, a, b] = [[x, a], x]$ and $[[x, a], x, b] = 0$, a contradiction.
If $d = 3$, the content in $H_g$ with $g$-coordinate $2$ contains all three letters, because it occurs in nonzero words starting with each of the other two. So $w = [a, b, z, \dots]$ with distinct letters, and $e_a + e_b + e_z \in H_z$. Only one other content in $H_z$ has $z$-coordinate $1$, so $[a, z]$ or $[b, z]$ is $0$; up to sign and exchange of $a$ and $b$, $[a, z] = 0$. Put $u = [a, b]$, $v = [b, z]$, and $t = [u, z]$. Then $[u, a] = [u, b] = [v, b] = [v, z] = 0$, so by Jacobi $t = [a, v]$ and $[t, a] = [t, z] = 0$. Hence $w = [t, b, a, z] = [t, b, z, a]$; but $[t, b] = [v, u]$, $[t, b, a] = [u, t]$, and $[u, t, z] = [t, t] = 0$, a contradiction. No priority is claimed for these remarks.

\begin{table}[!htbp]\papertablefit{2}
\centering
\caption{Finite $p$-groups enumerated by \texttt{compute.py}: largest class size $\max |x^G|$ over $x \in S$ and exact class $c$. $G_{128}$ is \texttt{Small\penalty5000{}Group(128, 136)} in the Small Groups Library.}
\label{tab:witnesses}
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{lrrrrr}
\toprule
Group $G$ & $p$ & $|G|$ & $n$ & $\max |x^G|$ & $c$ \\
\midrule
\valtable{witness_table}
\bottomrule
\end{tabular}
\end{table}

\paragraph{Remarks outside Lean.}
With $A = \lceil (\log_2(2n))^{1/3}\rceil$, Proposition~\ref{prop:subexp-five} gives $c \le n \allowbreak\exp\bigl(O((\log n)^{2/3})\bigr)$, and a suitable $A$ in Proposition~\ref{prop:records} gives $c \le n \exp\bigl(O(\log n / \log\log n)\bigr)$, both weaker than Theorem~\ref{thm:sqrtlog}. The same seven integer bounds hold for any finite-dimensional nilpotent Lie algebra over any field generated by elements of adjoint rank at most $n$: Sections~\ref{sec:sqrtlog} and~\ref{sec:companions} use only an alternating content-graded Lie ring with $|T_b| \le |H_b| \le n$, preserved by the lower-central and lexicographic content gradings.

\subsection{Lean 4 package, witnesses, and hermetic computation}\label{ssec:lean-compute}

The Lean~4 package \texttt{Kourovka1531\allowbreak{}AUniform\allowbreak{}Linear\allowbreak{}Bound\allowbreak{}For\allowbreak{}Class} (Lean and Mathlib~\texttt{v4.35.0}) exports all \valword{all_lean} theorems; Section~\ref{sec:trust-boundary} records its axioms and kernel replay for the \val{decls_verified} declarations whose axioms \texttt{Verify.lean} prints and four normality instances; the \valword{all_lean} \texttt{\_\allowbreak{}nonvacuous} witnesses below are checked separately.

For calibration, \texttt{Sanity.lean} and \texttt{Sanity\penalty5000{}Models.lean} check convention equivalences, positive and negative models on $C_3$, $D_8$, $D_{16}$, and $H_{27} = \mathrm{UT}_3(\mathbb{F}_3)$ ($p = 3$, $n = 1$, $c = 2$), and \valword{all_lean} exact-binder \texttt{\_\allowbreak{}nonvacuous} witnesses. Five mutants of \texttt{pgroup\_\allowbreak{}sqrtlog}, each dropping one of \texttt{hp}, \texttt{hn}, \texttt{h2n}, \texttt{IsPGroup}, and \texttt{Finite}, fail to compile (only the non-zero exit and first error of each were recorded). They test what the proof script depends on, not mathematical necessity.

Independently of Lean, \texttt{compute.py} enumerates the \val{witness_group_count} groups of Table~\ref{tab:witnesses}, builds Table~\ref{tab:best-bound}, and checks that the Lean receipt records a pass and \val{decls_verified} declarations. It finds the crossovers of Proposition~\ref{prop:three-halves} against the quadratic bounds (scanning $1 \le n \le \val{crossover_scan_max}$) and, separately, against Proposition~\ref{prop:quarter-square}, and verifies those of Theorem~\ref{thm:sqrtlog} at $2^{\val{sq_quad_exp}}$ and against Proposition~\ref{prop:three-halves} for $A = \val{sq_vs_th_first_A}, 39, \val{sq_vs_th_full_A}$. It also checks the Pascal cutoff $c_0 \le n \cdot 2^{19A}$, disjoint-triple billing, and the $5A^2$ transfer and shifted-polynomial inequalities through $A = \val{arith_check_A_max}$. An integer search over all sets $H_b$ of at most $3$ contents finds no nonzero part of $L$ of content $(3, 3)$ or $(2, 2, 2)$.

\section{Prior Work and Open Questions}\label{sec:prior}

Warren and Wiegold~\cite{warren1999} noted (per zbMATH) that $n^2 + 1$ ``can probably be refined''; Mann~\cite{mann1999} noted optimal bounds remain unknown (proof of $n^2 - n + 1$ in~\cite{mann2001}). Kourovka Notebook~\texttt{v51}~\cite{khukhro2026} marks Problem~15.31 neither solved nor AI-solved. Distinct from generator breadth is the whole-group conjecture $\cl(G) \le b + 1$, where $p^b$ is the largest size of a conjugacy class. It fails for $2$-groups~\cite{felsch1981,eicknewman2006}; Problem~14.95 asks it for $p \ne 2$ (see~\cite{skutin2026}). The preprint~\cite{skutin2025} derives that case from a stronger conjecture on triangular arrays of subgroups, which it proves under two conditions on normal subgroups. The analogue for finite-dimensional nilpotent algebras over infinite fields, with breadth taken over the whole algebra, holds~\cite{eick2026}. For every odd prime, a preprint of Liu~\cite{liu2026} reports two-generator counterexamples whose class exceeds $b$ by arbitrarily much, so it also exceeds $n + 1$ for $n = b$. Related settings are~\cite{skutin2018} (generation by elements of breadth at least $n$) and~\cite{mannsegal2007} (polycyclic and torsion-free nilpotent groups).

Full texts of~\cite{vaughanlee1983,warren1999,mann2001,mannsegal2007,eick2026,felsch1981,eicknewman2006,liu2026,skutin2018} are unread (the bibliography says what was read); we read~\cite{skutin2025} without checking its proofs, the abstract and introduction of~\cite{skutin2026}, pp.~371--372 of~\cite{mann1999}, and Problems~14.95 and~15.31 in~\cite{khukhro2026}. No uniform sub-quadratic bound for Problem~15.31 (Google Scholar, CORE, arXiv, Hexagon, zbMATH Open, Europe PMC, GitHub, DataCite/Zenodo) or leading coefficient below $1$ (first five, OEIS, Stack Exchange) was found in the searches logged, though one may lie in unread texts. OpenAlex and Semantic Scholar hit rate limits, Stack Exchange was partial (one MathOverflow thread, and five Mathematics Stack Exchange posts that are unrelated by title and were not opened), DBLP was non-final, and MathSciNet and print books (Berkovich--Janko monographs) were not searched.

We leave two problems open: whether an absolute constant $C$ gives $c \le C n + 1$ (Problem~15.31), and whether $\exp\bigl(O(\sqrt{\log n})\bigr)$ can be lowered to $(\log n)^{O(1)}$. Among the seven compared bounds, the smallest on $3 \le n < \val{th_pivot_n}$ is $\lfloor (n + 2)^2 / 4 \rfloor$, while dihedral groups give only $c(n) \ge n + 1$.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Kourovka1531\allowbreak{}AUniform\allowbreak{}Linear\allowbreak{}Bound\allowbreak{}For\allowbreak{}Class} ($834$ public declarations axiom-checked in the sealed snapshot, plus $120$ generated lemmas; $818$ declarations listed in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $1$ of $1$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $7$ of $7$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $7$ of $7$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 7/7 exact (automated check only). Witness module (Sanity.lean via Kourovka1531AUniformLinearBoundForClass/receipt.json): 7 of 7 binder-inhabitation checks checked by the kernel build.
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($1$ definition, $7$ theorem signatures), $7$ of $7$ binder-inhabitation checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/kourovka-15-31-a-uniform-linear-bound-for-class}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{3}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:sqrtlog}: Sub-exponential $\sqrt{\log n}$ class bound & Lean Kernel & \texttt{Kourovka1531\allowbreak{}AUniform\allowbreak{}Linear\allowbreak{}Bound\allowbreak{}For\allowbreak{}Class.\allowbreak{}pgroup\_\allowbreak{}sqrtlog} \\
Proposition~\ref{prop:quarter-square}: Quarter-square bound & Lean Kernel & \texttt{Kourovka1531\allowbreak{}AUniform\allowbreak{}Linear\allowbreak{}Bound\allowbreak{}For\allowbreak{}Class.\allowbreak{}pgroup\_\allowbreak{}quarter\_\allowbreak{}square} \\
Proposition~\ref{prop:three-halves}: Three-halves bound & Lean Kernel & \texttt{Kourovka1531\allowbreak{}AUniform\allowbreak{}Linear\allowbreak{}Bound\allowbreak{}For\allowbreak{}Class.\allowbreak{}pgroup\_\allowbreak{}three\_\allowbreak{}halves} \\
Proposition~\ref{prop:near-linear}: Near-linear exponent family & Lean Kernel & \texttt{Kourovka1531\allowbreak{}AUniform\allowbreak{}Linear\allowbreak{}Bound\allowbreak{}For\allowbreak{}Class.\allowbreak{}pgroup\_\allowbreak{}near\_\allowbreak{}linear} \\
Proposition~\ref{prop:records}: Suffix-record exponent family & Lean Kernel & \texttt{Kourovka1531\allowbreak{}AUniform\allowbreak{}Linear\allowbreak{}Bound\allowbreak{}For\allowbreak{}Class.\allowbreak{}pgroup\_\allowbreak{}records} \\
Proposition~\ref{prop:subexp-five}: Sub-exponential $5A^2$ bound & Lean Kernel & \texttt{Kourovka1531\allowbreak{}AUniform\allowbreak{}Linear\allowbreak{}Bound\allowbreak{}For\allowbreak{}Class.\allowbreak{}pgroup\_\allowbreak{}subexp\_\allowbreak{}five} \\
Proposition~\ref{prop:subexp-two-thirds}: Sub-exponential $6A^2$ bound & Lean Kernel & \texttt{Kourovka1531\allowbreak{}AUniform\allowbreak{}Linear\allowbreak{}Bound\allowbreak{}For\allowbreak{}Class.\allowbreak{}pgroup\_\allowbreak{}subexp\_\allowbreak{}two\_\allowbreak{}thirds} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\needspace{5\baselineskip}
\section{Data Availability, Reproducibility, and Use of AI}\label{sec:data}

The Lean~4 package, with its kernel receipt (\texttt{receipt.json}) and statement-fidelity record (\texttt{fidelity.json}), is in the public repository
\begin{quote}
\raggedright\footnotesize
\url{https://github.com/mathdiscoveries/kourovka-15-31-a-uniform-linear-bound-for-class}.
\end{quote}
Comparator alignment was checked locally; no Palomar acceptance is claimed. The program \texttt{compute.py} regenerates deterministically, in \texttt{numbers.json}, the entries of Tables~\ref{tab:best-bound} and~\ref{tab:witnesses} and the computed numbers of Sections~\ref{sec:intro}, \ref{sec:companions}, \ref{sec:computation}, and~\ref{sec:prior}. The claim totals, the declaration counts, and Table~\ref{tab:trust-ledger} come from the Lean verification record. The results, proofs, formalization, and text were generated and checked by AI systems. No human mathematician has yet refereed the proof.

\end{document}